\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,fullpage,microtype}
\usepackage{amsmath,amssymb,amsthm,thm-restate}
\usepackage{booktabs,tabularx,xcolor}
\definecolor{ink}{RGB}{18,59,115}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\boxproblem}[3]{%
  \begin{center}\fbox{\begin{minipage}{.96\linewidth}
  \smallskip\textsc{#1}\par\smallskip
  \begin{tabularx}{\linewidth}{@{}lX@{}}\textbf{Input:}& #2\\
  \textbf{Task:}& #3\end{tabularx}\smallskip
  \end{minipage}}\end{center}}
\title{Triangle counting faster than $O(m^{18/13})$}
\author{Tomohiro Koana\thanks{Graduate School of Information Science and Technology, The University of Tokyo, Japan.\newline Email: \texttt{tomohiro.koana@gmail.com}.}
\and Soh Kumabe\thanks{CyberAgent, Inc., Tokyo, Japan. Email: \texttt{kumabe\_soh@cyberagent.co.jp}.}}
\date{}
\hypersetup{pdfauthor={Tomohiro Koana and Soh Kumabe},
pdftitle={Triangle counting faster than O(m\string^(18/13))}}
\begin{document}
\maketitle
\begin{abstract}
We give a deterministic algorithm that counts the triangles containing each
edge of an $n$-vertex, $m$-edge graph in $O(n+m^{18/13-10^{-12}})$ time,
which improves on the $O_\varepsilon(n+m^{18/13+\varepsilon})$ bound of
Alon, Yuster, and Zwick (1997) for every fixed $\varepsilon>0$ and refutes
the Strong Triangle conjecture of Abboud and Vassilevska Williams (FOCS 2014).
Here $18/13$ comes from substituting the matrix multiplication exponent
$\omega=9/4$ into $2\omega/(\omega+1)$.
\end{abstract}

\noindent\textbf{AI use.}
GPT-6.2 Astra generated the proof of Theorem~\ref{thm:main}.
GPT-6.3 Astra wrote this manuscript.

\section{Introduction}

We consider the following problem.
\boxproblem{Triangle counting}
{A simple undirected graph $G=(V,E)$ with $n$ vertices and $m$ edges.}
{Return the number of triangles in $G$.}

\begin{restatable}{theorem}{mainresult}\label{thm:main}
Given a simple undirected graph with $n$ vertices and $m$ edges,
we can deterministically compute the number of triangles containing
each edge in $O(n+m^{18/13-10^{-12}})$ time.
\end{restatable}
Each triangle contributes to exactly three edge counts, so their sum
divided by three gives the total number of triangles.

\paragraph{Counting and listing triangles.}
A graph with $m$ edges can contain $\Theta(m^{3/2})$ triangles, as complete
graphs show. The method of Itai and Rodeh~\cite{ir} lets us list all
triangles of an $n$-vertex, $m$-edge graph in $O(n+m^{3/2})$ time.
Chiba and Nishizeki~\cite{cn} gave an $O(n+am)$-time listing algorithm,
where $a$ is the arboricity of the graph.

For counting triangles, the degree partition of Alon, Yuster, and
Zwick~\cite[Theorem~3.5]{ayz} gives a running time of
$O_\varepsilon(n+m^{2\omega/(\omega+1)+\varepsilon})$
for every fixed $\varepsilon>0$, where $\omega$ is the exponent of square
matrix multiplication. Bj\"orklund, Pagh, Vassilevska Williams, and
Zwick~\cite{bpvz} obtained the same exponent for listing all triangles
when there are at most $m$ of them. OpenAI~\cite[Theorem~1.1]{omega}
proved that $\omega=9/4$, so $2\omega/(\omega+1)=18/13$.

Duraj, Kleiner, Polak, and Vassilevska Williams~\cite[Open Problem~7.1]{dkpw}
asked whether one can beat this exponent for triangle counting.
\Cref{thm:main} does so for all edges at once. By their
reduction~\cite[Theorem~1.1]{dkpw}, counting inversions in each of $N$
given subarrays of an array of $N$ word-sized integers also takes
$N^{18/13-10^{-12}}$ total time up to polylogarithmic factors.

\paragraph{The previous bound.}
To obtain the bound of Alon, Yuster, and Zwick~\cite{ayz}, fix a degree
threshold $D$. At each vertex of degree at most $D$, test all unordered
pairs of neighbors for adjacency. Count each triangle at its first such
vertex in a fixed order, incrementing all three edge counters.
The degree sum $2m$ bounds the number of tests by $mD$ and the number
of higher-degree vertices by $2m/D$. Let $A$ be the adjacency matrix
of the graph induced by the higher-degree vertices. For each edge $uv$
of this graph, $(A^2)_{uv}$ counts the remaining triangles containing $uv$.

Balancing $mD$ and $(m/D)^\omega$ gives $D=m^{5/13}$ and
$mD=m^{18/13}$. With binary search in sorted adjacency lists and
\cref{lem:dense-int} for the matrix product, the total time is
$O_\varepsilon(n+m^{18/13+\varepsilon})$ for every fixed $\varepsilon>0$.
When $\Theta(m^{8/13})$ vertices have degree above this threshold,
$A^2$ has $\Theta(m^{16/13})$ entries, of which we need at most $m$.
We exploit this gap for vertices of degree close to $m^{5/13}$.

\paragraph{The Strong Triangle conjecture.}
Abboud and Vassilevska Williams~\cite[Conjecture~2]{aw} conjectured that
detecting a triangle on a word RAM requires
$\min\{n^{\omega-o(1)},m^{2\omega/(\omega+1)-o(1)}\}$ expected time.
See also~\cite{abfk} for the formulation in terms of $m$ alone.
When $m=\Theta(n^{13/8})$, both terms are $n^{9/4-o(1)}$.
At this density we can detect a triangle in $O(n^{9/4-(13/8)10^{-12}})$
time by checking whether any count returned by \cref{thm:main} is
positive. This contradicts the conjectured lower bound.

\paragraph{Running time in terms of $n$.}
Let $B$ be the adjacency matrix of $G$. Each closed walk of length
three from $v$ traverses a triangle through $v$ in one of two directions.
Thus $(B^3)_{vv}/2$ counts the triangles through $v$, and
$\operatorname{tr}(B^3)/6$ counts all triangles~\cite{ayz,latapy}.
By \cref{lem:dense-int}, we can compute these counts in
$O_\varepsilon(n^{9/4+\varepsilon})$ time for every fixed $\varepsilon>0$.
For $m=\Theta(n^2)$, the exponent of $n$ in \cref{thm:main} is
$36/13-2\cdot 10^{-12}>9/4$. It remains open whether one can count
triangles in an arbitrary $n$-vertex graph in $O(n^{9/4-\delta})$
time on a word RAM for some fixed $\delta>0$.

The stronger task of counting triangles for each edge suffices to
multiply two binary matrices over the integers~\cite[Section~2.2]{svx}.
Given $n\times n$ binary matrices $X$ and $Y$, form a tripartite graph
with $n$ vertices in each part. Use $X$ and $Y$ as the biadjacency
matrices between consecutive parts and join the first and third parts
completely. The edge from $i$ in the first part to $j$ in the third
lies in exactly $(XY)_{ij}$ triangles.

\paragraph{The exponent $4/3$.}
If $m=\Theta(n^{3/2})$ and the maximum degree is at most $\sqrt n$,
we can count all triangles with $O(n^2)=O(m^{4/3})$ adjacency tests.
On such graphs, Pant and Williams~\cite[Theorem~1]{pw} determine
which edges lie in triangles in $O(n^2\log\log n/\log n)$ expected
time using a Las Vegas algorithm with $\Theta(\log n)$-bit words.

For arbitrary graphs, reductions from 3SUM~\cite{kpp,pat} and Exact
Triangle~\cite{cx,vx} show that solving this detection problem in
$O(n+m^{4/3-\delta})$ time for some fixed $\delta>0$ would yield a truly
subquadratic algorithm for 3SUM and a truly subcubic algorithm for Exact
Triangle. Alman and Vassilevska Williams~\cite[Theorem~2]{avw} obtained
both improvements using tripartite graphs with two parts of size $N$
and a third of size at most $N^{0.12}$. They query only the edges between
the two large parts.

The weaker Triangle conjecture~\cite[Conjecture~7.1]{abkz} posits that
for some fixed $\alpha\in[1,2]$, detecting a triangle in graphs with
$m=\Theta(n^\alpha)$ requires $m^{4/3-o(1)}$ time.
The exponent in \cref{thm:main} remains above $4/3$.

\paragraph{Organization.}
\Cref{sec:overview} outlines the algorithm.
\Cref{sec:base,sec:select} give a binary tensor decomposition and use it
to compute selected entries of matrix products.
\Cref{sec:dense} bounds the asymptotic rank of dense matrix multiplication
over the rationals. \Cref{sec:integers} gives integer algorithms for both
kinds of products. \Cref{sec:counts} applies them to triangle counting
and proves \cref{thm:main} in \cref{sec:finish}.
In Appendix~\ref{sec:online} we prove \cref{thm:online}, which gives a
data structure for online queries to a single binary product.
Appendix~\ref{sec:explicit} gives a finite choice of the type length
for every prime.

\section{Overview}\label{sec:overview}

At the balance point of the degree partition, there are $O(m^{8/13})$
vertices of degree at least $m^{5/13}$. In terms of the vertex bound
$N:=m^{8/13}$, the degree threshold is $N^{5/8}$. We handle the vertices
near this threshold separately. In the resulting problem, both ends of
each of at most $N^{13/8}$ queries have degree at most $N^{5/8}$.
We count common neighbors for all the queries.

\paragraph{How many product entries do we need?}
With $N$ vertices and maximum degree at most $N^{5/8}$, enumerating all pairs
of neighbors can cost $N^{9/4}$ time. We map the two endpoints of each
query to buckets, using $R$ buckets on either side. An integer matrix
product counts all two-edge walks between each pair of buckets.
For a query $(y,z)$ we must subtract the walks whose endpoints map to
the same buckets as $y,z$ but differ from $y,z$ in at least one position.

We choose the maps so that the average number of unwanted walks per
query is $O(N^{9/4}/R^2)$. To identify their middle vertices, we split
the middle vertices into chunks of size at most $r$ and use a separate
product for each chunk. We can afford $f$ products with
$fR^2\asymp N^{9/4}$ if we save a fixed power of $R$ per product.
Each product has at most $N^{13/8}$ requested entries. At the boundary
$R=N^{13/16}$, we have $f\asymp N^{5/8}$, so covering the middle
vertices requires $r\ge N/f=\Theta(R^{6/13})$.
In \cref{sec:counts} we choose $R$ slightly larger so that each product
has at most $R^{1.9993}$ requests and inner dimension at most $R^{.4621}$.

\paragraph{Sharing the cost of the products.}
We exploit the freedom to compute many independent products together.
We first describe the construction over the binary field. We organize
the monomials of a tensor in a tree. At each split two of the three
coordinates determine the chosen child. Encoding the choice on the
remaining coordinate creates
independent copies and a matrix dimension. When the output can read
the choice, the resulting substitution takes each output variable
to at most one variable. When only the inputs can read it, we use
a high-rate systematic binary code. Its exceptional positions can
mix many outputs, but their frequency is small enough to control a
fractional moment of the number of affected outputs.

We retain the independent copies created at splits where only the inputs
can determine the child. We reuse the other copies, keeping the exceptional positions
separate when we sum over rank terms. The retained copies compute different
products required by the graph algorithm. We choose digit permutations
deterministically from the requests, share input encodings across bands of
rows and columns, and trace the decoder backwards from the requested entries.
The fractional moment then bounds the number of states that we visit.

Alman and Vassilevska Williams~\cite[Sections~4.1 and~4.4]{avw}
use restricted decoding for offline and online entry queries.
Alman, Nogler, and Vassilevska Williams~\cite[Theorem~1.1 and Corollary~1.2]{anw}
give a preprocessing and query tradeoff for rectangular products.
Their application at inner dimension $R^{1/2}$ handles about $R^{3/2}$
queries per product. We need a larger number of requests at a smaller
inner dimension. In \cref{sec:base,sec:select}, we exploit the availability
of many independent products to meet both requirements.

\paragraph{Correcting the projected counts.}
We choose the endpoint maps one bit at a time to bound the total number
of unwanted walks. Each unwanted walk differs from the query in some
endpoint bit. For each bit test, we use selected entries of integer
products to recover the contributing middle vertices. We subtract the
contributions of previously recovered vertices at each pass. Merging
the lists lets us subtract each middle vertex's full excess multiplicity
exactly once. The bound on the total excess ensures that only a small
fraction of the queries need another round.

Logarithms are natural unless we specify the base. We use $\widetilde O$
to suppress fixed powers of a logarithm of the input size. Unless specified
otherwise, $[a]:=\{1,\ldots,a\}$ for
each positive integer $a$. Parameters are local to their sections.

\section{A binary decomposition for many products}\label{sec:base}

We need a short bilinear decomposition whose output vectors have small
support on average after taking a fractional power. For a bilinear map,
a \emph{rank term} multiplies a linear form in each of the two inputs
and adds the product times a fixed output vector to the answer.
The \emph{length} of a decomposition is its number of rank terms.
We discard terms with a zero factor. For each term $i$, let $s_i$ be
the number of nonzero coordinates of its output vector, counted across
all products.

\begin{restatable}{lemma}{binarybase}\label{lem:base}
Let $\theta:=9\cdot10^{-7}$ and $\mu:=10^{-10}$.
There are fixed positive integers $A,B,G$ with $A\ge2$ and a bilinear
decomposition over $\mathbb F_2$ of length $R$ for $G$ independent
products of shape $(A\times B)(B\times A)$ such that
\begin{equation}\label{eq:base}
\begin{aligned}
B&\ge A^{2311/5000},\qquad 1\le G\le A^{49/100},\\
R&\le \sum_{i=1}^R s_i^\theta < G A^{2+\mu}.
\end{aligned}
\end{equation}
\end{restatable}
We prove \cref{lem:base} in \cref{sec:parameters}.
We use the first five completion operations from the construction of
OpenAI~\cite[Section~12.1, (12.8)]{rect}. The separation of a shared
list of variables is related to the semidirect sum construction of
B.~Li~\cite[Section~2]{li}. We need to control the support of every
output vector while retaining the copies created at nodes where the
output cannot determine the chosen child.

\subsection{The seed tensor and its tree}\label{sec:seed}

Represent a bilinear map by a trilinear polynomial, with $X$ naming the
output coordinates and $Y,Z$ the two input lists. A rank term is a
product of three linear forms, one per list. Its \emph{output support}
consists of the coordinates present in the $X$ form. A \emph{restriction}
makes a linear substitution on each list. A substitution on one list
is \emph{monomial} if it sends every old variable to zero or a scalar
times one new variable. A monomial substitution cannot enlarge the
support of a linear form. Tensor products pair the coordinate indices in each list
and multiply coefficients. Thus term counts multiply, and the output
supports of product terms are Cartesian products.

For each integer $k\ge1$, define $D_k:=\sum_{i=1}^k x_i y_i z_i$. Tensoring by $D_k$
gives $k$ copies with independent variables on all lists. For each
pair of sides $U,V$, let $J_{UV}(l)$ denote a \emph{dot factor} of
size $l$, having one coordinate on the remaining side and $l$
paired coordinates on $U,V$. For example
$J_{YZ}(l)=x_0\cdot\bigl(\sum_{j=1}^l y_j z_j\bigr)$. The tensor
\[
J_{XY}(e)\otimes J_{XZ}(f)\otimes J_{YZ}(h)
=\sum_{i=1}^e\sum_{j=1}^f\sum_{k=1}^h
x_{ij} y_{ik} z_{kj}
\]
up to relabeling is the ordinary product of shape
$(e\times h)(h\times f)$.

Start with a tensor whose support consists of three \emph{colors}
$B_0:=\{100\}$, $A_0:=\{001\}$, and $C_0:=\{010\}$ in the order
$X,Y,Z$. Each monomial has coefficient one.
Their owners are $X,Z,Y$, respectively. Each owner can test whether
its color is present using only its own coordinate. The tensor is the
coefficient of the first nonzero order in the polynomial two-term
decomposition
\begin{equation}\label{eq:seed}
(x_0+t x_1)(y_0+t y_1)(z_0+t z_1)-x_0 y_0 z_0.
\end{equation}

The sign in \cref{eq:seed} is valid in every characteristic. A \emph{readable tree}
of supported
monomials splits them successively into subsets. At every split,
conditional on previous choices, either member of a specified pair
of sides can individually determine the chosen child from its
coordinate. The leaves are single monomials. We maintain a readable
tree conditional on each color, initially trivial.

A \emph{completion} of size $m\ge2$ centered at color $i$ takes
$m$ tensor copies and keeps the color words containing at most one
distinct noncenter color. The word of all $i$'s now has color
$i$. Every other retained word has the color of the noncenter
present. The new flag tests are that all center flags occur, or that
some flag of the corresponding noncenter occurs. Each test uses only
the owner's coordinates. Give the coordinates on each side weight
one if that side's new flag test is true, and zero otherwise. The
total weight on a word is one precisely on the retained words and
two on the others. Multiply each variable by $t$ to its weight.
If the old polynomial has first order $d$, first replace its
parameter by $t^2$ before taking the power. The desired order
is $2md+1$, while all higher old orders now contribute at orders
at least $2md+2$. Thus the retained tensor is again the leading
coefficient. Off the old support one may extend the flag tests
arbitrarily. Within a new color $j\ne i$, the owners of $i,j$
each read the full color word using their respective old flags.
Split by this word, then process the old trees in the slots successively.
The new color $i$ has a fixed word and needs only the old trees.

After finitely many completions delete one color by setting to zero
its owner's coordinates having that flag. The owners of the two
remaining colors both read the surviving color choice. Following this
split by their conditional trees gives a full readable tree.

Let $b$ be the product of the completion sizes. The resulting
\emph{seed tensor} $T$ is the leading coefficient of a polynomial
with $2^b$ rank terms. Index the terms by labels in $\{0,1\}^b$,
with bit one for the product of three binomials in \cref{eq:seed}
and bit zero for $-x_0y_0z_0$. For each term, the $X$
coordinates in its support have their ones only in positions of
ones of that label, because a zero bit originally permits only
$x_0$. Powers of $t$ and projections preserve this property.

\subsection{A rational distribution on the leaves}\label{sec:law}

For a probability distribution on the leaves, each split contributes the
probability of reaching its node times the entropy of the conditional
child distribution. The entropy of a distribution $(p_i)_i$ is
$-\sum_i p_i\log p_i$, with $0\log 0:=0$.
Call a reader pair \emph{incident} if it contains $X$ and
\emph{nonincident} otherwise. Let $S$ be the sum of the contributions
of $XY,XZ$ and let $H$ be the sum for $YZ$. We construct a rational
distribution satisfying
\begin{equation}\label{eq:entropy}
b=48,\qquad S=b\log 2,\qquad
.4636<\frac{2H}{b\log 2}<.4638,
\end{equation}
with the output word uniform on $\{0,1\}^b$.

At each stage the $X$-words are partitioned into a set $P$
allowed in color $B_0$ and a complementary set $Q$ allowed
in either other color. Let $\rho:=|P|/2^b$. Within each color
we use a rational law making $X$ uniform on its allowed set,
with conditional incident sum equal to the logarithm of the size
of that set. Let $h_i$ denote the conditional nonincident sum of
color $i$. Initially $P=\{1\}, Q=\{0\}$, $b=1$,
$\rho=1/2$, and all $h_i=0$.

At a completion centered at $B_0$, the new active set is $P^m$.
In either new inactive color $j$, the $B_0/j$ pattern is
determined by membership of each slot in $P,Q$, excluding all
active. Choose the pattern with probability proportional to the
number of output words realizing it, then choose independently the
old conditional laws within its slots. The output is uniform on the
complement of $P^m$. At a completion centered at an inactive
color $i$, the new inactive set is $Q^m$. The new active
color has the analogous $B_0/i$ pattern, excluding all inactive,
again weighted by the number of output words. For the other
inactive color $j$, every word over $i,j$ containing $j$
has the same allowed output set $Q^m$. Use the probabilities
of the five-stage construction in this subsection. Any such mixture gives uniform
output on $Q^m$.
For pure-center patterns always use independent old laws.

The partition and conditional incident sum follow by induction.
For an incident pattern split, its disjoint output sets have
cardinalities $u_s$ and probabilities $u_s/u$ with
$u=\sum_s u_s$. Its entropy plus the expected $\log u_s$
equals $\log u$, by expansion. For a nonincident split each
branch already has the same allowed set and the same incident
sum. Independent slot laws contribute their sums additively because
later conditional laws are unchanged by earlier slots.

We split only when more than one color word is possible.
A completion of size $m$ changes the length from $b$ to $b':=mb$. At a $B_0$-centered step,
\begin{equation}\label{eq:active}
\rho'=\rho^m,\quad h'_{B_0}=m h_{B_0},\quad
h'_j=m\frac{(\rho-\rho') h_{B_0}+(1-\rho) h_j}{1-\rho'}
\quad(j\ne B_0).
\end{equation}

The coefficients come from the slot probabilities conditioned on
not all slots being active. At an inactive center $i$, with other
inactive color $j$,
\begin{equation}\label{eq:inactive}
\rho'=1-(1-\rho)^m,\qquad
h'_{B_0}=m\frac{\rho h_{B_0}+(\rho'-\rho)h_i}{\rho'},\qquad
h'_i=m h_i.
\end{equation}

For $h'_j$, add the entropy of the pattern distribution to
the expected sum of the old slot scores. Here the active-color
slot probabilities are conditioned on at least one active slot.
All these laws are rational if the pattern probabilities are rational.

Use the five centers $B_0,A_0,C_0,B_0,C_0$ of sizes
$2,2,2,3,2$. At the three inactive centers the respective
distributions on $ij,ji,jj$ are
\[
(1/3,1/3,1/3),\qquad (3/7,3/7,1/7),\qquad (3/8,3/8,1/4).
\]

At sizes $b=2,4,8$, the successive active densities are
$1/4,7/16,175/256$. At $b=4$ the only nonzero score
is $h_{C_0}=\log3$. At $b=8$ the inactive scores are
$h_{C_0}=2\log3$, $h_{A_0}=\log7$, since the three
pattern weights are proportional to $3,3,1$, whose logarithms
are the old slot sums. At $b=24$, by \cref{eq:active},
$\rho_{24}=(175/256)^3=5359375/16777216$.
\[
h_{C_0}-h_{A_0}
=\frac{3(1-175/256)}{1-\rho_{24}}\log(9/7)
=\frac{65536}{46987}\log(9/7).
\]

At $b=48$, $1-\rho_{48}=(1-\rho_{24})^2$ and the new
score $h_{A_0}$ exceeds the new $h_{C_0}$ by
\begin{equation}\label{eq:bonus}
z=\frac{11}{4}\log2-\frac34\log3-
\frac54\frac{65536}{46987}\log(9/7).
\end{equation}

Indeed, $(11/4)\log2-(3/4)\log3$ is the entropy of
$(3/8,3/8,1/4)$, and the expected number of $A_0$ slots is $5/4$.
Terminate keeping $B_0,A_0$, with probabilities
$\rho_{48},1-\rho_{48}$. The output is uniform and the
incident sum equals $b\log2$ by the same disjoint-partition
calculation. The weighted score
$(\rho h_{B_0}+(1-\rho)h_{C_0})/b$ equals $9\log3/64$
at $b=4$ and is unchanged by each subsequent step,
by \cref{eq:active,eq:inactive}. The final choice of $A_0$ instead of $C_0$
therefore gives
\begin{equation}\label{eq:score}
H/b=\frac{9}{64}\log3+\frac{1-\rho_{48}}{48} z.
\end{equation}

To bound $H/b$ by rational numbers, for
$1\le x\le2$, let $v:=(x-1)/(x+1)$. The first eight
terms $2\cdot\bigl(\sum_{j=0}^7 v^{2j+1}/(2j+1)\bigr)$ bound $\log x$
from below and the remaining tail is at most
$2v^{17}/(17(1-v^2))$. This follows by integrating the
geometric series for $2/(1-v^2)$ from zero to $v$.
Substitution at $2,3/2,9/7$, adding $\log2$ for $3$,
gives
\[
.69314<\log2<.69315,\quad 1.09861<\log3<1.09862,\quad
.25131<\log(9/7)<.25132.
\]

Substitution in \cref{eq:bonus} gives $.643<z<.645$, and \cref{eq:score} then gives
\cref{eq:entropy}.

\subsection{Disjoint recovery sets for a binary code}\label{sec:code}

We use the multiplicity codes of Kopparty, Saraf, and
Yekhanin~\cite[Sections~3--4]{ksy}. The direction interpolation is
related to that of R.~Li and Wootters~\cite[Lemma~2.5 and Corollary~2.6]{lw}.
We require many disjoint sets of bits from which we can recover a
single bit by a linear map.

Fix an integer $r\ge4$. For each positive multiple $d$ of $r$, define
\[
u:=2^d,\qquad s:=2^{d/r},\qquad
D:=s(u-1),\qquad P:=d u^r\binom{s+r-1}{r}.
\]

There is a field $F$ of size $u$. Starting over $\mathbb F_2$,
adjoin a root of a nonlinear irreducible factor of $X^u-X$
until this polynomial splits. Factoring nonconstant polynomials
recursively into smaller degrees supplies irreducible factors,
and quotienting by one gives a field by the Euclidean algorithm.
Each adjoining step adds a new root. The derivative of $X^u-X$
is one, so all $u$ roots are distinct. They form a field by
iterated squaring, which shows the $u$-th power preserves sums
and products, and by closure under inversion of nonzero roots.
This field is a vector space of dimension $d$ over
$\mathbb F_2$, since a maximal independent set spans and a basis
of size $l$ gives $2^l$ elements. Fix such a basis and regard
each field element as $d$ bits.

For an $r$-variable polynomial $f$ and a tuple $\alpha$ of
nonnegative integers, let $D^\alpha f(x)$ be the coefficient of
$T^\alpha=\prod_i T_i^{\alpha_i}$ in $f(x+T)$.
Let $|\alpha|:=\sum_i\alpha_i$. The coefficients $D^\alpha f(x)$ are \emph{Hasse derivatives},
defined without division by factorials. For each polynomial over $F$ of total degree
strictly less than
$D$, the corresponding $P$-bit word of the binary code is the array $(D^\alpha f(x))_{x\in F^r,\ |\alpha|<s}$
written in bits. These are binary linear functions of the
coefficient bits. The number of tuples of order less than $s$
is $\binom{s+r-1}{r}$, as one can append a slack variable to
obtain $r+1$ nonnegative integers totaling $s-1$ and place
$r$ separators among $s-1$ marks.

\paragraph{Dimension.}

For nonzero $f$, its multiplicity $m_x(f)$ is the smallest
order of a nonzero derivative at $x$. We prove
\begin{equation}\label{eq:zeros}
\sum_{x\in F^r}m_x(f)\le (\deg f)u^{r-1}.
\end{equation}

For one variable, the multiplicity is the largest power of
$(X-x)$ dividing the polynomial, by expansion at $x$.
The sum over distinct points is at most the degree, since
powers of distinct linear factors are coprime. For the induction, use the expansion
$f(X',Y)=\sum_{j=0}^k f_j(X')Y^j$, with $f_k\ne0$
and $X'$ comprising $r-1$ variables. For fixed $x'$
choose $\alpha$ with $|\alpha|=m_{x'}(f_k)$ and
$D^\alpha f_k(x')\ne0$. The univariate polynomial
$g(Y)=\sum_{j=0}^k D^\alpha f_j(x')Y^j$ has degree $k$.
The coefficient with index $(\alpha,m_y(g))$ at $(x',y)$
is nonzero by expansion of $f(x'+T',y+T_r)$. Hence
\[
\sum_{y\in F}m_{(x',y)}(f)\le u m_{x'}(f_k)+k .
\]

Sum over $x'$ and apply the induction hypothesis to $f_k$,
whose degree is at most $\deg f-k$. This proves \cref{eq:zeros}.

If a polynomial of degree less than $D$ gave the zero word
while nonzero, every point would have multiplicity at least
$s$, contradicting \cref{eq:zeros} since $D<su$. Thus the dimension
of the code over the binary field is
$d\binom{D+r-1}{r}$. Its ratio to $P$ is
\[
\prod_{j=0}^{r-1}\frac{s(u-1)+j}{u(s+j)}
\ge 1-\frac r u-\frac{r(r-1)}{2s}
\ge 1-\frac{r^2}s .
\]

Indeed, each factor is at most one and its deficit is
$(s+(u-1)j)/(u(s+j))\le1/u+j/s$. A product of factors in
$[0,1]$ is at least one minus the sum of their deficits, by
induction. Also $\binom{s+r-1}{r}\le s^r$, by counting
nondecreasing $r$-tuples from $s$ choices, and $d\le u$.
In particular $P\le u^{r+2}$. Thus the dimension is at least
\begin{equation}\label{eq:rate}
P-C_r P^{1-\varepsilon_r},\qquad
C_r:=r^2,\quad \varepsilon_r:=\frac1{r(r+2)},
\end{equation}
since $1/s=u^{-1/r}\le P^{-1/(r(r+2))}$.

\paragraph{Recovery from disjoint sets of bits.}

Fix a point $x$. Use direction vectors $v=(1,z)$ with
$z\in F^{r-1}$. The punctured lines
$\{x+t v:t\in F\setminus\{0\}\}$ are disjoint for distinct
$z$, because their first coordinate determines $t$.
For $g_v(t)=f(x+t v)$, expansion in one more formal variable
gives
\begin{equation}\label{eq:line}
D^j g_v(t)=\sum_{|\alpha|=j} v^\alpha D^\alpha f(x+t v).
\end{equation}

Consequently all its univariate derivatives of orders less
than $s$ at every nonzero $t$ are determined linearly by
the bits at points on that punctured line. These univariate
values determine $g_v$ linearly. Indeed, two univariate
polynomials of degree less than $D$ agreeing there to these
orders have a difference with at least $s(u-1)=D$ roots
counting multiplicities, and hence are identical. An injective
linear map has a linear inverse on its image by mapping an
image basis back, and this inverse extends to the ambient
space by completing the basis. In particular we can compute
every $D^j g_v(0)$ with $j<s$.

Partition $F$ into $u/s$ sets of size $s$. The Cartesian
products of $r-1$ such sets partition the direction parameters
$z$ into $(u/s)^{r-1}$ grids. One recovery set consists of
all code bits at all points of the punctured lines for one
grid. For each fixed $j<s$, \cref{eq:line} at $t=0$ gives
the values on the grid of the polynomial
\[
\sum_{\substack{\alpha'\in\mathbb Z_{\ge0}^{r-1}\\
|\alpha'|\le j}}
z^{\alpha'} D^{(j-|\alpha'|,\alpha')} f(x).
\]

Each individual variable has degree less than $s$. The
polynomial is uniquely determined by the grid values, by the
univariate root bound applied one variable at a time. Again
the recovery is linear. Taking its coefficients for all
$j<s$ recovers every derivative recorded at $x$. In
particular one can recover any specified one bit of any
such derivative by a binary linear combination of the bits
in this recovery set, since all $F$-linear operations are
binary linear and coordinate extraction in the chosen basis is
binary linear.

Recovery sets for a single specified bit are disjoint and avoid
all bits at its own point. Recovery sets for different chosen bits
need not be mutually disjoint. The two reader lists in the tensor
application are already disjoint between pieces indexed by those
bits.

We now choose the length of the code to encode one bit per label.

\begin{lemma}\label{lem:code}
For each fixed integer $r\ge4$ and all sufficiently large integers $k$,
there is a binary linear encoding of $k$ bits into $P$ slots with
$2k\le P=O_r(k)$. Each input bit has a designated slot containing that
bit and $J:=\lfloor k^{1-3/r}\rfloor$ pairwise disjoint recovery sets.
Each set recovers the bit by a binary linear combination.
Outside at most $C_r P^{1-\varepsilon_r}$ exceptional slots, each
slot contains zero or a single input bit, with $C_r,\varepsilon_r$ as in \cref{eq:rate}.
\end{lemma}
\begin{proof}
For sufficiently large $k$, let $d$ be the least positive
multiple of $r$ giving $P\ge2k$. In one increment
$d\mapsto d+r$, the ratio of successive $P$'s is at
most $2^{1+r^2+r}$, since $d$ increases by a factor at
most two, $u$ by $2^r$, and $s$ by two. Thus
$P=O_r(k)$. The dimension in \cref{eq:rate} is at least $k$ for
large enough $k$. Choose a maximal independent set of
columns of a binary generator matrix, and pick $k$ columns
in that set as pivots. On the entire independent set the
values can be prescribed uniquely, since its submatrix is
invertible. Encode $k$ arbitrary binary values by
prescribing them on the pivots and zero on the other
independent columns. All these independent slots are therefore
zero or a single input bit. The remaining slots, at most
$C_r P^{1-\varepsilon_r}$, are exceptional and may each
involve up to $k$ input bits.

Let $L:=\lceil P/k\rceil$. Since
$s^r/r!\le\binom{s+r-1}{r}\le s^r$ and $s^r=u$,
we have $\log k=(r+1)\log u+O_r(\log\log u)$.
Consequently
\[
\frac{\log((u/s)^{r-1})}{\log k}
\ \longrightarrow\ \frac{(r-1)^2}{r(r+1)}
=1-\frac3r+\frac4{r(r+1)}.
\]

We may keep exactly $J=\lfloor k^{1-3/r}\rfloor$ disjoint
recovery sets per pivot for large enough $k$. We have
\begin{equation}\label{eq:labels}
2k\le P=O_r(k),\qquad L=O_r(1),\qquad
\log J=(1-3/r)\log k+O_r(1).\qedhere
\end{equation}
\end{proof}

\subsection{Separating a shared list of variables}\label{sec:separation}

We apply \cref{lem:code} to separate pieces of a tensor while keeping
the substitutions on both reader lists monomial.

\begin{lemma}\label{lem:sep}
Let $T_1,\ldots,T_k$ be tensors whose reader lists $U,V$ are disjoint
between pieces. The third list $W$ may be shared. For the parameters
of \cref{eq:labels}, there is a binary restriction
\begin{equation}\label{eq:separate}
D_{kL}\otimes\left(\sum_i T_i\right)
\ \longrightarrow\
J_{UV}(J)\otimes\left(\bigoplus_{i=1}^k T_i\right),
\end{equation}
where the direct sum has independent variables on all three lists.
Both reader maps are monomial. On list $W$ at most
$C_rP^{1-\varepsilon_r}$ slots can replace one variable by a sum of
several variables, and each such sum contains at most $k$ variables.
For $k=1$ the identity suffices with $P=u=L=J=1$ and no exceptional slots.
\end{lemma}
\begin{proof}
The claim for $k=1$ follows from the identity. For $k>1$, use
the encoding of \cref{lem:code}.

Discard $kL-P$ slots and index the rest by the code coordinates.
At each old $W$-coordinate encode its $k$ new
copies by the code, using zero for a copy that is absent. Thus in
slot $v$ the substitution on $W$ uses row $v$ of the binary
encoding map. In piece $i$, for the $j$-th recovery set of
pivot $i$, take exactly the slots with coefficient one in that
binary recovery combination. Send each reader variable of that
piece in those slots to its new copy indexed by $(i,j)$.
Send reader variables of that piece in all unused slots to zero.
The choices are well defined because the recovery sets are disjoint
within a pivot and the reader lists are disjoint between pieces.
For each fixed pair of reader coordinates in piece $i$ the old
coefficient is a linear form in $W$. Summing over the selected
slots recovers that form on copy $i$, with both reader coordinates
bearing the same dot index $j$. This proves \cref{eq:separate}. It also works
when different pivots are bits at the same field point.

In this substitution both reader maps are monomial. For a fixed
old slot outside the exceptional set, the shared-list map is
monomial too. In an exceptional slot a single coordinate on the
shared list can be replaced by at most $k$ coordinates.
\end{proof}

We use
the same pivots, code and slot indexing for all applications of
\cref{eq:separate} to disjoint prefix blocks at a fixed tree node. The labeling
of actual pieces within those blocks may depend on the prefix.

\subsection{Exact types and independent copies}\label{sec:types}

Fix the tree of \cref{sec:seed} and the distribution of \cref{sec:law}. Let $n$ be
a sufficiently large multiple of all leaf probability denominators.
For each node $\nu$, the number of slots of the $n$-fold
power reaching it is prescribed by the leaf counts. If its child
counts are $n_1,\ldots,n_l$, let
\[
k_\nu:=\frac{(\sum_i n_i)!}{\prod_i n_i!}.
\]

Let $I$ denote the nodes whose readers include $X$, and
$M$ those whose readers are $Y,Z$. Only nonterminal nodes
are used in products over nodes. Let
\[
k_I:=\prod_{\nu\in I} k_\nu,\qquad
k_M:=\prod_{\nu\in M} k_\nu,\qquad
L_* := \prod_\nu L_\nu .
\]

Use \cref{eq:labels} at each nontrivial node with $r=r_o$ in $I$ and
$r=1000$ in $M$. Let $r_i:=1000$. We choose the integer $r_o\ge4$ in
\cref{sec:parameters}. For fixed tree and dimensions,
\begin{equation}\label{eq:types}
\log k_I=n b\log 2+O(\log n),\qquad
\log k_M=nH+O(\log n),\qquad L_*=O(1).
\end{equation}

Indeed $\log(s!)=s\log s-s+O(\log(s+1))$ for $s\ge1$
by bounding the sum of $\log j$ between the integral of
$\log x$ from 1 to $s$ and that integral plus $\log s$.
Each node thus contributes $n$ times its entropy contribution
up to $O(\log n)$. Positive entropy implies exponential
growth of $k_\nu$, while zero entropy gives $k_\nu=1$.
This justifies the large-size condition in \cref{eq:labels}.

For one copy of $T^{\otimes n}$ we obtain the restriction
\begin{equation}\label{eq:tree}
D_{k_I}\otimes D_{k_M}\otimes D_{L_*}\otimes T^{\otimes n}
\ \longrightarrow\
D_{k_I}\otimes D_{k_M}\otimes
J_{XY}(e)\otimes J_{XZ}(f)\otimes J_{YZ}(h_*),
\end{equation}
where $e,f,h_*$ are the respective products of $J_\nu$ over
the three reader pairs. Factor the
old diagonal slots as one $D_{k_\nu L_\nu}$ per node. Process
nodes in any fixed order with parents first. Inductively, processed
child words are recorded on all three sides, giving a direct sum
of independent prefix blocks. The original tensor within a block
is restricted to the corresponding prefix support, tensored with
all previous dot factors. In each block the positions reaching the
next node are known. The two readers separately determine the child
word in these positions, so they can project to the prescribed
child counts and distinguish its $k_\nu$ possible words. Apply
\cref{eq:separate} to these disjoint reader pieces using the node's own
auxiliary factor, preserving previous dot indices and all unused
auxiliary factors. Every prefix block uses the same $k_\nu$
and the same auxiliary slot labeling, since the child counts are
fixed. The blockwise restrictions can differ on the original
coordinates, since the prefix is visible to all sides. This maintains
the invariant. At the end each full word is a single original
monomial with coefficient one, and each sequence of the prescribed
child words gives one such word. The independent blocks are indexed
by all node choices, yielding the two diagonal factors on the
right of \cref{eq:tree}.

One further projection is useful for support counting. In
$T^{\otimes n}$, keep only original $X$-words with exactly
$bn/2$ ones. No desired monomial is lost, since the prescribed
leaf counts make the $X$-marginal uniform on the $b$-bit
words. Formally, \cref{eq:tree} still works after this initial projection.
Keep the original coordinate as a redundant label on
each side until the final relabeling. The code is applied
separately at each shared coordinate and the readers also preserve
their old coordinates as labels. Thus projection by weight commutes
through each of the substitutions with the same projection on
the redundant label. At the leaves each block consists of its
prescribed monomial times the dot factors, so the final projection
acts as the identity. Also every prescribed prefix has extensions,
since one may order the prescribed children in the remaining
positions of each node successively.

Fix an integer $a\ge1$. Repeat \cref{eq:tree} on $a$ copies, reusing
only the $D_{k_I}$ factor that reappears on the right.
Use a separate input factor $D_{k_M L_*}$ for each repetition,
and keep the resulting $D_{k_M}$ from each one as a batch
index. All prior dot factors and prior batch indices are carried
unchanged. At the end take just one of the $k_I$ copies.
This gives a restriction
\begin{equation}\label{eq:repeat}
D_{k_I}\otimes
(D_{k_M L_*}\otimes T^{\otimes n})^{\otimes a}
\ \longrightarrow\
D_{k_M^a}\otimes
(J_{XY}(e)\otimes J_{XZ}(f)\otimes J_{YZ}(h_*))^{\otimes a}.
\end{equation}

Tensor \cref{eq:repeat} with a copy of the same restriction with the
two inputs interchanged. Define the resulting dimensions and batch size by
\begin{equation}\label{eq:dimensions}
A:=(ef)^a,\qquad B:=h_*^{2a},\qquad G:=k_M^{2a}.
\end{equation}

In particular different batch members have independent variables.
For every still unused nonincident node and repetition, its original
auxiliary slot is untouched by all earlier substitutions. It is a
separate factor of the old diagonal index. This remains true even if
previously processed nonincident substitutions have spread one
$X$-coordinate over many prefix blocks. Thus the exceptional
status of such a slot is a property of the original rank label.
Incident steps can use indices affected by previous substitutions,
but every incident step is monomial on $X$ for every slot.

\subsection{Rank and output support}\label{sec:rank}

We apply \cref{eq:repeat} and its input interchange to the polynomial rank
terms of \cref{sec:seed}. The linear maps of
\cref{sec:code,sec:separation,sec:types} are binary and
independent of the parameter. The coefficient at the first target
order gives the exact desired tensor. More explicitly, if the seed
has leading order $d_0$, the product of the seed powers has
leading order $D=2\cdot a\cdot n\cdot d_0$. All lower coefficients vanish
before applying the restrictions. For each polynomial rank term
expand its three forms as sums of coefficients times powers of
$t$. Its coefficient of order $D$ is the sum over all
nonnegative $i,j,k$ with $i+j+k=D$ of the products of
the three coefficient forms of orders $i,j,k$, respectively.
This introduces at most $(D+1)^2$ terms per old term and cannot
increase the support bound for any one of them. Consequently
\begin{equation}\label{eq:rank}
R\le (D+1)^2 k_I^2
\left(k_M L_* 2^{bn}\right)^{2a}.
\end{equation}

For $0<\theta<1$ let
\[
W_\theta:=\sum_{t=bn/2}^{bn}
\binom{bn}{t}\binom{t}{bn/2}^{\theta}.
\]

In one seed power a rank label of weight $t$ has at most
$\binom{t}{bn/2}$ output coordinates after the initial
projection in \cref{sec:types}, by its bit support in \cref{eq:seed}. Smaller
weights give zero. In a fixed nonincident node with $k=k_\nu>1$,
among its $k L_\nu$ original slots at most
$C_{r_i}P_\nu^{1-\varepsilon_{r_i}}$ can multiply the current
support by more than one. By \cref{lem:sep}, an exceptional slot
increases support by a factor of at most $k$. For
$\theta<\varepsilon_{r_i}$, summing the $\theta$-powers of the
support factors over all $kL_\nu$ slots gives at most
\begin{equation}\label{eq:slots}
k L_\nu+C_{r_i} P_\nu^{1-\varepsilon_{r_i}} k^\theta
\le k L_\nu (1+C_{r_i}),
\end{equation}
since $k\le P_\nu\le kL_\nu$. The original slot for every
nonincident node is a separate index even across repetitions, by
\cref{sec:types}. Thus we can multiply the bounds in \cref{eq:slots} while summing over
the Cartesian product of all original rank labels. All other
restrictions in \cref{eq:repeat} are monomial on the output, apart from the
seed substitution already counted. Collisions of resulting
coordinates and cancellations of coefficients only decrease
support. Let $C_*:=(1+C_{r_i})^{|M|}$. The sum over the labels satisfies
\begin{equation}\label{eq:moment}
\sum_i s_i^\theta
\le (D+1)^2 k_I^2
\left(k_M L_* C_* W_\theta\right)^{2a}.
\end{equation}

No independence between different output queries is assumed in
this argument.

It remains to make the exponent of $W_\theta$ sufficiently
close to $\log 2$. Let
$h(x):=-x\log x-(1-x)\log(1-x)$ with endpoint values zero.
For $x=t/(bn)$ the binomial probability bound
$\binom{v}{w}\le\exp(vh(w/v))$ follows from the probability
of exactly $w$ successes in $v$ independent trials of success
probability $w/v$ being at most one. Hence a summand in
$W_\theta$ is at most
\[
\exp\left(bn\left[h(x)+\theta x h(1/(2x))\right]\right).
\]

We bound the exponent explicitly at $\theta=9\cdot10^{-7}$.
Let $t':=x-1/2$. Integrating $h''(x)=-1/(x(1-x))\le-4$
from the maximum, and using continuity at the endpoint, gives
$h(x)\le\log2-2(t')^2$. Also $x h(1/(2x))=x h(t'/x)\le t'(1-\log t')$.
Indeed $-(1-y)\log(1-y)\le y$ by differentiation and $x\le1$.
At zero the right hand side is interpreted by continuity.
We have $1-\log\theta<17$, since
$\log10=3\log2+\log(5/4)<19/8$ by \cref{sec:law} and
$\log(1+z)\le z$ for $z\ge0$, and $\theta>2\cdot10^{-7}$, $\log2>.69314$.
For $0\le t'\le\theta$, monotonicity of $t'(1-\log t')$
gives $\theta xh(1/(2x))\le17\theta^2$. For $t'\ge\theta$
we have
\[
-2(t')^2+\theta x h(1/(2x))
\le -2(t')^2+17\theta t'\le 289\theta^2/8
\]
by completing the square. It follows that
\begin{equation}\label{eq:weight}
W_\theta\le (bn+1)
\exp\big(bn(\log 2+289\theta^2/8)\big).
\end{equation}

\subsection{Choice of parameters}\label{sec:parameters}

We choose the code dimension and repetition count to obtain the required
support bound.

\binarybase*
\begin{proof}

Here $\theta<1/(1000\cdot1002)=\varepsilon_{1000}$.
With $r_o,a$ fixed and $n$ tending to infinity
on the prescribed multiples, \cref{eq:labels,eq:types,eq:dimensions} give
\[
\begin{aligned}
\log A &= a(1-3/r_o) n b\log2+O(\log n),\\
\log B &= 2a(1-3/1000)nH+O(\log n),\\
\log G &= 2a nH+O(\log n).
\end{aligned}
\]

The limiting $\log_A B$ is larger than
$.4636\cdot .997=.4622092>.4622$, and for sufficiently large $r_o$
the limiting $\log_A G$ is less than $.49$.
By \cref{eq:moment,eq:weight},
\[
\limsup_n\log_A\left(\frac{\sum_i s_i^\theta}{G}\right)
\le \frac{2(1+1/a+289\theta^2/(8\log 2))}{1-3/r_o}.
\]

As $r_o,a$ increase the right side tends to
$2+289\theta^2/(4\log2)<2+\mu$, using $\log2>.69314$.
Choose $r_o$ and $a$ large enough to give strict slack, then
a sufficiently large fixed $n$. For instance
$r_o=a=10^{13}$ suffice, by substituting the lower bound for
$\log2$ and the upper bound in \cref{eq:entropy}. Every remaining output column
has at least one entry, so its $\theta$-power is at least one.
Consequently the support sizes satisfy \cref{eq:base}.
\end{proof}

\subsection{An example of the separation}

To illustrate \cref{eq:separate} independently of the parameter estimates, start with
$x(y_1z_1+y_2z_2)$, with $Y,Z$ reading the two pieces.
Take four diagonal slots. For the shared $X$ variable use
the four substitutions $x_1$, $x_2$, $x_1+x_2$, and $0$.
For piece 1, the disjoint recovery sets for the two dot indices
are $\{1\},\{2,3\}$. For piece 2 they are
$\{2\},\{1,3\}$. In each set relabel both reader variables
by its piece $i$ and dot index $j$. All unused reader
variables go to zero. For $j=2$ the two coefficients are
\[
x_2+(x_1+x_2)=x_1,\qquad
x_1+(x_1+x_2)=x_2.
\]

For $j=1$ the coefficient is already $x_i$. We have
therefore obtained exactly
\[
\sum_{i=1}^2 x_i\cdot(y_{i1}z_{i1}+y_{i2}z_{i2}).
\]

Slot 3 may be used by both pieces because the readers have
separate variables for them. That slot doubles the support of
one old $X$-coordinate. The estimate \cref{eq:slots} deals with the
analogue of this multiplication of supports in large codes.

\section{Computing selected entries of binary products}\label{sec:select}

We convert the support bound of \cref{lem:base} into a running time
bound for a list of requested entries. The input matrices for different
products may be arbitrary and unrelated. We choose permutations from the
request list, encode each input band once, and trace the decoder backwards
from the requests. Throughout this section, let
\[
\beta:=\frac{4621}{10000},\qquad c:=\frac{7}{10000},
\qquad \lambda:=\frac1{10000}.
\]

\begin{lemma}\label{lem:select}
Let $L\ge2$ and let $f$ be an integer
in $[L^{49/100},L^2]$. Given $f$ explicit pairs of binary matrices
of sizes $L\times d$ and $d\times L$, where
$1\le d\le L^\beta$, and a list of at most $fL^{2-c}$ pairwise distinct
triples (product number, row, column), we can compute
all those entries over $\mathbb F_2$ deterministically in
$O(fL^{2-\delta_*})$ word time, with
$\delta_*:=5\cdot10^{-10}$.
\end{lemma}
\begin{proof}
We first give the uniform construction of the maps and then analyze encoding and decoding.

\paragraph{Choosing the fixed maps.}
Use the decomposition of \cref{lem:base}. Let $R_0$ be its length,
let $C$ be its $GA^2\times R_0$ output matrix, and for each column
$i$ let $s_i$ be the number of ones in column $i$. After discarding
zero terms we have $s_i\ge1$. By \cref{eq:base},
\begin{equation}\label{eq:decomp}
\begin{aligned}
u&=\mu=10^{-10},\\
B&\ge A^{2311/5000},\qquad G\le A^{49/100},\\
R_0&\le S_\theta:=\sum_i s_i^\theta < G A^{2+u}.
\end{aligned}
\end{equation}

We can find the maps uniformly. Start with the rational
constants in \cref{eq:decomp}, and search over successive integer bounds $h\ge2$
with $h^{10}\le L$. At bound $h$, enumerate positive $A,B,G,R_0\le h$ with $A\ge2$
and all binary entries in the three maps. Reject any candidate with
a zero term. Verify each coefficient
of the trilinear identity, including the cross-product indices.
Check the dimension bounds by integer powers. To check the strict
support bound in \cref{eq:decomp}, round each summand in $S_\theta$ upwards
and $GA^{2+u}$ downwards to multiples of $1/h^2$ by integer-power
comparisons. At successive bounds the same fixed candidate can be
tested more accurately. The strict margin guarantees acceptance at a
fixed finite $h$. These tests use arrays of $O(h^4)$ bits for
the maps, indices and counters of polynomial size, and arithmetic on
$O(\log L)$ bits up to fixed constant factors for the rational
exponents. Only the search up to the first successful fixed bound
can occur. This costs a constant independent of $L$, with a possibly
very large value. For the bounded sizes where no base was found, use
the elementary product. The same convention applies to all subsequent
lower thresholds on $L$.

\paragraph{Tiling and encoding.}

Let $k$ be the largest integer with $A^k\le L^{1-\lambda}$. Define $a:=A^k$ and
\[
b:=B^k,\quad h:=G^k,\quad t:=\lceil L/a\rceil,
\quad v:=\lceil f/h\rceil,\quad P:=GA^2.
\]

In this paragraph $h$ denotes a batch size. We have
$a>L^{1-\lambda}/A,\ h\le L^{49/100}\le f$, and $b\ge d$
for large enough $L$, since $(1-\lambda)2311/5000>\beta$.
Both this test and the test $k\ge1$ can simply be performed.
Use the elementary product if either fails. Pad the inner dimension
to $b$, divide the products into $v$ batches of $h$ and the
two outer dimensions into $t$ bands of length $a$, padding
with zeros. A \emph{tile} is one batch and a pair of bands. On a tile the
$k$-fold tensor power of the base computes exactly the required
products. Pairing indices identifies its $k$ batch digits with one
batch index in $[h]$. The two sets of outer digits and the inner
digits have the same interpretation.

There are $T=vt^2$ tiles, and
$fL^2\le TP^k\le8fL^2$ by $v\le2f/h$ and $t\le2L/a$.
We allow the same permutations of the batch, row and column digits
in all tiles. Apply the batch permutation on both input lists, the
row permutation on the left, and the column permutation on the
right. Apply all three to the request indices, keeping links back
to the original positions. We choose the permutations before encoding,
using the weights in \cref{eq:row-weight}.

Compute the left encodings once per batch and row band, and the right
encodings once per batch and column band. They are tensor powers of
$R_0$-by-$GAB$ binary matrices. The inequality $GAB\le R_0$
holds because the slices of the tensor at distinct left input entries
have nonempty disjoint support in the other two lists, and each
rank-one summand contributes rank at most one to that flattening.
Consequently a digit-at-a-time application has intermediate array sizes
at most $R_0^k$. Each digit transformation costs constant time per
entry up to indexing factors. Using a tilde for factors polynomial
in $\log L$, the entire cost, including the padded inputs, is
\begin{equation}\label{eq:encoding}
\widetilde O(vt R_0^k)
= \widetilde O\big(fL a^{1+u}\big)
= \widetilde O\big(fL^{2-\lambda+u}\big).
\end{equation}

Indeed $v\le2f/h,\ t\le2L/a$, and $R_0^k\le h a^{2+u}$.
This is the reason to leave polynomially many bands even though the
inner dimension can be padded.

\paragraph{Decoding.}

For a tile with $w$ requests, work backwards from its
output positions through the tensor power of the output map. At
level $j$, a \emph{state} has a prefix of $j$ output digits and a suffix
of $k-j$ rank indices. A state with $j>0$ needs the states
obtained by replacing its last output digit by each index in the
support of the corresponding row of the base map. Generate and
deduplicate these states using sorting and retain their links. At
$j=0$ a state needs only one multiplication of the stored left and
right encodings. A forward traversal now evaluates all requested
entries. This computes the same linear map as applying each digit
in succession to the entire array of products. At each step, every
predecessor with nonzero coefficient was included.

\paragraph{Choosing the permutations.}

Let $\mathcal Q$ be the full list of requests. By the tiling and
the hypothesis on the number of requests,
$T P^k\le8fL^2$ and $|\mathcal Q|\le fL^{2-c}$.
Use rational upper bounds $\sigma_i\ge s_i^{\theta-1}$ such that
\[
\sum_i s_i\sigma_i < P A^u.
\]

The strict inequality in \cref{eq:decomp} lets us round each power upward to a
multiple of $1/D$ for increasing powers of two $D$. Since $\theta,u$ are rational,
the upward rounding and strict inequality test use only integer powers after
clearing denominators. The rounding error in the sum is at most $\sum_i s_i/D$, so
the search terminates at a fixed finite $D$. It can also be included in the
enumeration of the finite maps by testing increasing precision at successive bounds.
For each row $x$ of $C$, let $F(x)$ be the sum of the weights of the columns
containing a one in row $x$. Summing by columns gives
\begin{equation}\label{eq:row-weight}
F(x):=\sum_{i:C_{xi}=1}\sigma_i,
\qquad \frac1P\cdot\left(\sum_x F(x)\right)
=\frac1P\cdot\left(\sum_i s_i\sigma_i\right)<A^u.
\end{equation}

Identify each output digit with the group
$\mathbb Z_G\times\mathbb Z_A\times\mathbb Z_A$, in the order batch, row, column.
Let $x_m(q)$ denote the original $m$-th output digit of request $q$. Choose one
translation $\Delta_m$ of each digit, used throughout all tiles. These permutations
act separately on the batch, row and column coordinates. Apply them to the inputs
and carry the requests with them. In particular, the same permutation of the batch
indices acts on both input lists. All sharing of the input encodings across tiles is
preserved.

Choose the translations from digit $k$ down to digit $1$. Initially each request has
weight one. At digit $m$, choose the translation $\Delta$ minimizing
\[
\sum_{q\in\mathcal Q} w_q F(x_m(q)+\Delta),
\]
then choose $\Delta_m$ to be the minimizing shift and multiply each $w_q$ by
$F(x_m(q)+\Delta_m)$. For each fixed request its translated digit visits every digit
once among the $P$ choices. By \cref{eq:row-weight} the minimum is at most
$A^u\cdot(\sum_q w_q)$ for the weights before the update. Consequently at every
level $0\le j\le k$,
\begin{equation}\label{eq:shifts}
\sum_{q\in\mathcal Q}\prod_{m=j+1}^k F(x_m(q)+\Delta_m)
\le |\mathcal Q| A^{u(k-j)}.
\end{equation}

Translations subsequently chosen for earlier digits do not change this product.
Empty lists are immediate.

The search costs $O(kP(1+|\mathcal Q|))$ arithmetic operations. At a given step all
weights have a common denominator dividing $D^k$, and the numerators with this
denominator are at most a fixed constant to the power $k$, multiplied by at most
$|\mathcal Q|$ for sums. All these integers have $O(\log L)$ bits since $P,D$ and
the entries of $F$ are fixed, $k=O(\log L)$, and $f\le L^2$. This adds only
$\widetilde O(1+|\mathcal Q|)$ word time including digit conversions.

\paragraph{Counting the states.}

At level $j$, fix a suffix $I=(i_{j+1},\ldots,i_k)$ of rank indices and let
$s(I):=\prod_{m=j+1}^k s_{i_m}$. Count states across all tiles. There are at most $T P^j$
prefix choices including the tile. Another upper bound is
\[
Q_I:=\sum_{q\in\mathcal Q}\prod_{m=j+1}^k
C_{x_m(q)+\Delta_m,\,i_m},
\]
where the zeros and ones are counted as integers. Indeed a request reaches the
suffix only when all its displayed entries are one, and it determines its own
prefix.

If $s(I)\ge L^c$, use the bound $TP^j$ and enlarge it to $T P^j L^{-c\theta}s(I)^\theta$.
Otherwise use the bound $Q_I$ and enlarge it to $Q_I L^{c(1-\theta)} s(I)^{\theta-1}$.
Thus the total number of states at level $j$ is at most
\begin{equation}\label{eq:states}
\begin{aligned}
&T P^j L^{-c\theta} S_\theta^{k-j}
+ L^{c(1-\theta)}\cdot\left(\sum_I Q_I s(I)^{\theta-1}\right)\\
&\quad\le T P^k L^{-c\theta} A^{u(k-j)}
+ L^{c(1-\theta)}\cdot\left(\sum_{q\in\mathcal Q}
\prod_{m=j+1}^k F(x_m(q)+\Delta_m)\right)\\
&\quad\le 9 fL^{2-c\theta+u}.
\end{aligned}
\end{equation}

To derive \cref{eq:states}, expand $Q_I$, move the sum over requests outside
the sum over $I$, and factor the independent sums over rank indices.
The factor for digit $m$ is at most $F(x_m(q)+\Delta_m)$ by the
upward rounding. Now use \cref{eq:shifts}, $TP^k\le8fL^2$, and $|\mathcal Q|\le fL^{2-c}$.

There is no need to enumerate suffixes or test either case in the
algorithm. The traversal generates only the predecessors of current
states, at most $R_0$ per state, then sorts and deduplicates.
This charges acquisition as well as evaluation. The cost of visiting
tiles, distributing requests and writing answers is
$\widetilde O(T+fL^{2-c})$, with $T=O(fL^{2\lambda})$
up to a base-dependent factor. Each state and link uses
$O(\log L)$ bits up to fixed factors. Merging sorted halves
uses a logarithmic number of linear passes. Even an implementation
doing digit conversions and threshold arithmetic bit by bit fits the
suppressed factors. All addresses have logarithmic bit length.

Combining \cref{eq:encoding} and the state count at the $k+1$ levels gives
the claimed time because
\[
c\theta-u=5.3\cdot10^{-10}>\delta_*,
\qquad \lambda-u>\delta_*,
\qquad c>\delta_*,\qquad 2\lambda<2-\delta_* .
\]

The strict inequalities absorb the logarithmic factors.
\end{proof}

\paragraph{Order of operations.}
We summarize the algorithm of \cref{lem:select} to specify which
pointwise products the algorithm actually computes.
\begin{enumerate}

\item Obtain the finite maps and the rational upper weights.
   Compute the band and batch sizes. Assign every request a
   tile, a digit sequence and its original ID.
\item With the whole request list, minimize the weighted sum at
   one digit at a time, from right to left. Save the shifts.
   No encoded inputs are needed in this step.
\item Apply these shifts to both the requests and the corresponding
   input coordinates. Store one transformed left array per
   batch and row band, and one transformed right array per
   batch and column band.
\item In each occupied tile initialize level $k$ with the requested
   output digits. For $j=k,k-1,\ldots,1$, expand the states of
   level $j$ along the nonzeros in the decoder row at the last
   output digit. Sort by predecessor key, coalesce equal keys
   into level $j-1$, and retain the links for evaluation.
\item At level zero only, multiply the corresponding pair of encoded
   entries at each distinct key. Process levels $1,\ldots,k$
   by summing along the saved links. Return the final entries
   to the recorded IDs.
\end{enumerate}

The moment estimate \cref{eq:states} controls the $k+1$ sets of states
and their links. Rebuilding a full input encoding for each tile
would write $T R_0^k\ge T P^k\ge fL^2$ entries, since
the same flattening argument on the output gives $R_0\ge P$.
Sharing the encoding is
possible because the left transformation sees no column band,
the right transformation sees no row band, and the shifts are
global.

\section{Dense multiplication over the rationals}\label{sec:dense}

For the dense integer products in \cref{sec:dense-int}, we need a
rational decomposition with an arbitrarily small fixed loss in the
exponent. We follow the catalytic value method of
B.~Li~\cite[Theorem~2.1 and Sections~3.1--3.2.1]{li}.
In \cref{sec:value} we prove superadditivity by a finite binomial
expansion. In \cref{sec:profile} we apply it to polynomial multiplication
to obtain the exponent $9/4$.

\subsection{Rank and degeneration}\label{sec:tensor}

Let $F:=\mathbb Q$. All spaces in this section are finite dimensional over $F$.
A tensor in three spaces is an array of scalars in chosen bases, also written
as a trilinear polynomial in three lists of variables. Its \emph{rank} is the
smallest number of products of three linear forms, one from each list, whose
sum is the tensor. A tensor product pairs the first spaces, the second
spaces, and the third spaces. A direct sum keeps every list disjoint. Define
\[
D_r:=\sum_{i=1}^r x_i y_i z_i,
\qquad M(a,b,c):=\sum_{i=1}^a\sum_{j=1}^b\sum_{k=1}^c x_{ij}y_{jk}z_{ki}.
\]

Let $M_s:=M(s,s,s)$ and $J_h:=M(1,h,1)$. The \emph{volume}
of $M(a,b,c)$ is $abc$. The unit tensor is $D_1$. Tensor products of
matrix multiplication tensors multiply the three dimensions coordinatewise,
by pairing indices. Permuting modes of a matrix multiplication tensor
permutes its dimensions, after relabeling and transposing lists if needed.

A restriction applies a linear transformation to each of the three spaces.
In variable language these are linear substitutions. Restrictions cannot
increase rank. We denote a \emph{degeneration} by $U\leadsto V$. This means there
are substitutions with entries rational functions in a formal parameter
$t$, over $F$, whose resulting array has constant term $V$ and no
negative powers in its Laurent series. The entries of each substitution
may themselves have poles. Any nonzero rational function has a Laurent
expansion with finite pole order, by factoring a power of $t$ and
inverting a polynomial with nonzero constant term one coefficient at a
time. This notion includes restrictions. Degenerations tensor together.
They compose because in a first degeneration one can replace $t$ by
$t^B$, with $B$ greater than the sum of the three maximum pole orders
of the second substitutions. Its error then has strictly positive order
even after the second substitution.

Let $R(U)$ be the rank of $U$ and define its \emph{asymptotic rank} by
$\rho(U):=\lim_{k\to\infty}R(U^{\otimes k})^{1/k}$.
For nonzero $U$ the limit equals the infimum. Indeed, rank is
submultiplicative under tensor products by multiplying decompositions.
For any fixed $b$, writing $k=qb+r$ with $0\le r<b$ bounds the
limsup by $R(U^{\otimes b})^{1/b}$, since the finitely many residual
terms have bounded rank. The infimum bounds the liminf. The zero case has
limit zero. It follows directly that $\rho$ is submultiplicative,
invariant under mode permutations, and satisfies
$\rho(U^{\otimes r})=\rho(U)^r$.

If $U\leadsto V$, then $\rho(U)\ge\rho(V)$. To prove this, take the
tensor power of the substitutions with the same formal parameter on all
$k$ factors. Apply it to an optimal ordinary rank decomposition of
$U^{\otimes k}$. Each of the three transformed linear forms of a rank term has Laurent
order at least $-Ck$, where the constant $C$ bounds the pole orders of
the original substitutions. The constant coefficient of their product is
a sum of at most $(3Ck+1)^2$ products of linear forms over $F$. Indeed,
the first two orders lie between $-Ck$ and $2Ck$ and the third is then
forced. The resulting tensor is $V^{\otimes k}$. Taking $k$-th roots
and passing to the limit gives $\rho(V)\le\rho(U)$.

Define $\omega_{\mathbb Q}:=\log_2\rho(M_2)$. For each integer $s\ge2$, $\rho(M_s)=s^{\omega_{\mathbb Q}}$.
In fact $M_s^{\otimes k}=M_{s^k}$ is sandwiched by restrictions between
the powers of $M_2$ of orders $\lfloor k\log_2 s\rfloor$ and
$\lceil k\log_2 s\rceil$, by zero padding. Taking $k$-th roots proves
the equality. It also holds at $s=1$. The flattening of $M_s$ against
the first mode has rank $s^2$, since its $s^2$ first-mode slices have
pairwise disjoint nonempty supports in the remaining two modes. Each
rank-one tensor contributes at most one to this matrix rank. This proves
$\omega_{\mathbb Q}\ge2$, and summing the $s^3$ monomials proves
$\omega_{\mathbb Q}\le3$.

\subsection{Separating the summands of a semidirect sum}\label{sec:untwist}

For tensors $T_1,\ldots,T_q$ with a common third space, define their
\emph{semidirect sum} $X:=\boxplus_{i=1}^q T_i$ by keeping the first
two variable lists disjoint across summands and sharing the third list. If needed,
unused coordinates are included as zeros.
Analogous definitions hold for either of the other shared modes.

For each positive integer $p$, define
\[
H_p:=\sum_{0\le j,k<p,\ j+k<p} x_j y_k z_{j+k}.
\]

Ordinary polynomial multiplication with input lengths $p,p$ degenerates
from $D_{2p-1}$. Evaluate at $2p-1$ distinct rational-function points
$1,t,t^2,\dots,t^{2p-2}$, multiply corresponding values, and interpolate
the polynomial of degree at most $2p-2$. The interpolation matrix is
invertible because a polynomial of degree at most $2p-2$ with that many
distinct roots is zero. The root bound follows by dividing out linear
factors successively. This gives an exact identity over $F(t)$, hence
a degeneration over $F$ in the sense of \cref{sec:tensor}. Discarding output coordinates
of degree at least $p$ gives $D_{2p-1}\leadsto H_p$.

For a semidirect sum $X=\boxplus_{i=1}^q T_i$ sharing the third mode, we obtain
\begin{equation}\label{eq:untwist}
D_{4q}\otimes X\leadsto
J_q\otimes\left(\bigoplus_{i=1}^q T_i\right).
\end{equation}

To see this, first degenerate $D_{4q}$ to $H_{2q}$, using one unused
coordinate. In this tensor product a copy of $T_i$ occurs for each
$j,k\ge0$ with $j+k<2q$, occupying first block $(i,j)$, second
block $(i,k)$, and third block $\ell=j+k$. Let $c_i:=q+i-1$.
Multiply these blocks respectively by the three powers of $t$ with
integer exponents $c_i^2-2jc_i$, $-2kc_i$, and $\ell^2$.
The total order is $(j+k-c_i)^2$. Only the terms with $j+k=c_i$ survive. For each
$i$ these give $c_i+1\ge q$ disjoint pairs of first and second blocks
sharing the same third block. Keep $q$ pairs. Different $i$ now use
different third blocks as well. This is exactly \cref{eq:untwist}.

Suppose each $T_i$ is isomorphic to some fixed $T$, with changes of
basis allowed on the shared space. The right side of \cref{eq:untwist} is now
$D_q\otimes J_q\otimes T$, since the copies are disjoint there. Writing
$D_{4q}=D_q\otimes D_4$ and reusing the surviving $D_q$ inductively
gives, for every $a\ge1$,
\begin{equation}\label{eq:reuse}
D_{q4^a}\otimes X^{\otimes a}
\leadsto D_q\otimes(J_q\otimes T)^{\otimes a}.
\end{equation}

Indeed, after applying the degeneration to a first copy, the surviving
$D_q$ is still present to operate on the next copy with its own
$D_4$. This is a finite sequence of compositions.

\subsection{Superadditivity of the catalytic value}\label{sec:value}

For each nonzero tensor $T$, define its \emph{catalytic value} by
\[
V(T):=\sup\left\{\left(\frac{\operatorname{vol} B}
{\operatorname{vol} A}\right)^{1/k}
: A\otimes T^{\otimes k}\leadsto B,\quad k\ge1\right\},
\]
where $A,B$ are arbitrary matrix multiplication tensors of positive
integer dimensions. Since a nonzero coordinate restricts to the unit after
rescaling, $V(T)\ge1$. Permuting the modes preserves this quantity. It
is monotone under degeneration by composition. It is supermultiplicative,
because any two witnessing degenerations can be raised to a common power
of their input exponents and tensored. More explicitly, witnesses of
orders $k,\ell$ can respectively be raised to powers $\ell,k$, giving
one witness of order $k\ell$ for the tensor product, with the product
of the original two ratios after taking the corresponding roots. Also
\begin{equation}\label{eq:value}
V(T^{\otimes a})=V(T)^a,
\qquad V(K\otimes T)=\operatorname{vol}(K)V(T)
\end{equation}
for every matrix multiplication tensor $K$.
For $V(T^{\otimes a})\le V(T)^a$, reinterpret a witness of order
$k$ for $T^{\otimes a}$ as a witness of order $ak$ for $T$.
For $V(K\otimes T)\le\operatorname{vol}(K)V(T)$, move $K^{\otimes k}$
to the catalyst $A$ in a witness of order $k$.
Supermultiplicativity gives both reverse inequalities, since the identity
degeneration implies $V(K)\ge\operatorname{vol}(K)$.

For each witness $A\otimes T^{\otimes k}\leadsto B$, tensor the witness
with its two cyclic rotations. The three copies of $A$ combine to
$M_{\operatorname{vol} A}$, and likewise for $B$. The properties of
$\rho$ in \cref{sec:tensor} imply
\begin{equation}\label{eq:rank-value}
(\operatorname{vol} B)^{\omega_{\mathbb Q}}
\le (\operatorname{vol} A)^{\omega_{\mathbb Q}}\rho(T)^{3k},
\qquad V(T)\le\rho(T)^{3/\omega_{\mathbb Q}}.
\end{equation}

Thus the supremum is finite, and the unit has value one.

For a semidirect sum $X$ of $q$ copies isomorphic to $T$, \cref{eq:reuse} implies
\begin{equation}\label{eq:copies}
V(X)\ge q V(T)/16.
\end{equation}

Indeed, let $s:=q4^a$. The tensor $M(s,s,1)$ restricts to $D_s$
by retaining only diagonal first variables. On the right side of \cref{eq:reuse}
discard all but one copy in $D_q$. By \cref{eq:value} and monotonicity this gives
$s^2 V(X)^a\ge q^a V(T)^a$.
Taking $a$-th roots and letting $a\to\infty$ proves \cref{eq:copies}.
We remove the factor $16$ by passing to a tensor power.

\begin{lemma}\label{lem:superadd}
For any nonzero tensors $T,S$ sharing one mode,
\begin{equation}\label{eq:superadd}
V(T\boxplus S)\ge V(T)+V(S).
\end{equation}
\end{lemma}
\begin{proof}
Expand the $b$-th power. Keep the choices using exactly $j$ copies of
$T$. This is a restriction on the two unshared lists, since those lists
record the sequence of summand choices. The surviving semidirect sum has
$\binom bj$ copies isomorphic to $T^{\otimes j}\otimes S^{\otimes (b-j)}$, by
permuting the tensor positions. From \cref{eq:value,eq:copies}
and supermultiplicativity, for every such $j$,
\[
16 V(T\boxplus S)^b\ge\binom bj V(T)^j V(S)^{b-j}.
\]

Sum over $j=0,\ldots,b$, take $b$-th roots, and let $b\to\infty$.
The factor $(16(b+1))^{1/b}$ tends to one, giving \cref{eq:superadd}.
\end{proof}

\subsection{The polynomial multiplication tensor}\label{sec:profile}

We use \cref{lem:superadd} to bound the growth of the catalytic value
of polynomial multiplication.

\begin{lemma}\label{lem:dense-exp}
Over $\mathbb Q$, the asymptotic rank of $M_2$ satisfies
$\omega_{\mathbb Q}=\log_2\rho(M_2)\le9/4$.
\end{lemma}
\begin{proof}
For positive integers $p,q$, let $P_{p,q}$ be the tensor that multiplies
polynomials of lengths $p,q$ and returns all $p+q-1$ coefficients.
Define $v_{p,q}:=V(P_{p,q})$. By symmetry $v_{p,q}=v_{q,p}$.
By \cref{eq:value}, $v_{p,1}=p$ because $P_{p,1}$ is a matrix multiplication
tensor of volume $p$.

We use a simple block degeneration. For a bilinear map $U\times V\to W$
and subspaces $V'\subseteq V,W'\subseteq W$ whose image on
$U\times V'$ is contained in $W'$, choose complementary bases. Scale
the $V'$ variables by $t^{-1}$ and the $W'$ output coordinates by
$t$. There is no pole term. The surviving map is the semidirect sum of
the restriction to $U\times V'\to W'$ and the induced quotient
$U\times(V/V')\to W/W'$, sharing $U$. Accordingly the original
value is at least the sum of their values by \cref{eq:superadd} whenever both
pieces are nonzero, as in the two applications below.

Apply this to the map multiplying one length-$p$ polynomial by two
length-$q$ polynomials, with two separate outputs. Here the polynomial
variable is $z$. On the second input and output use the kernel of
$(b_1,b_2)\mapsto b_1+zb_2$. The restricted input pairs are
$(-zb,b)$ of length bound $q$ in each coordinate, hence have
$b$ of length $q-1$. The restricted output similarly drops one
coefficient. The quotient input is the full space of length $q+1$,
and the quotient output the full space of length $p+q$, since the
linear map fills all those degrees. The two pieces are therefore
$P_{p,q-1}$ and $P_{p,q+1}$. The original map is $P_{p,q}$
tensored with a matrix multiplication tensor of volume two. This yields
\begin{equation}\label{eq:concave}
2v_{p,q}\ge v_{p,q-1}+v_{p,q+1}\qquad(q\ge2).
\end{equation}

Next consider $P_{p,3q+p-1}$. Retain in its second input the leading
and trailing blocks of $q$ coefficients each, of indices
$[0,q-1]$ and $[2q+p-1,3q+p-2]$. Their outputs occupy disjoint
intervals $[0,p+q-2]$ and $[2q+p-1,3q+2p-3]$. The restricted map
is two copies of $P_{p,q}$ with the first input shared, of value
$2v_{p,q}$ by \cref{eq:value}. The quotient second-input indices are
$[q,2q+p-2]$ and quotient output indices are $[p+q-1,2q+p-2]$.
Reversing both lists about the common upper endpoint $2q+p-2$
turns the terms $x_i y_j z_{i+j}$ into $x_i y'_{i+k}z'_k$
for $0\le i<p$, $0\le k<q$. This is $P_{p,q}$ with the last
two modes swapped. Thus
\begin{equation}\label{eq:triple}
v_{p,3q+p-1}\ge3v_{p,q}.
\end{equation}

For fixed $p$, consecutive differences in the second index are
nonincreasing by \cref{eq:concave}. Summing them from $q$ through $3q+p-2$
and using \cref{eq:triple} gives $2v_{p,q}\le(2q+p-1)(v_{p,q+1}-v_{p,q})$.
By symmetry it follows that
\[
\frac{v_{k+1,k+1}}{v_{k,k}}
\ge\left(1+\frac{2}{3k}\right)\left(1+\frac{2}{3k-1}\right)
\ge(1+1/k)^{4/3}.
\]

The lower bound $(1+1/k)^{4/3}$ follows from $(1+x)^{3/2}\ge1+3x/2$ for $x\ge0$, which
follows by differentiating the difference. Multiplication of the ratios
and $v_{1,1}=1$ give $v_{p,p}\ge p^{4/3}$. Interpolation from
\cref{sec:untwist} and \cref{eq:rank-value} give $v_{p,p}\le(2p-1)^{3/\omega_{\mathbb Q}}$.
Comparing logarithms and letting $p$ tend to infinity yields
$4/3\le3/\omega_{\mathbb Q}$, so $\omega_{\mathbb Q}\le9/4$.
\end{proof}

\section{Exact integer products}\label{sec:integers}

Counting triangles requires the multiplicities of projected walks.
For selected entries we construct a decomposition over each of several
prime fields and recover the integers from their residues. For dense
products we clear the denominators of a rational decomposition.

\subsection{Selected entries}

We first extend \cref{lem:select} to polynomially bounded integer inputs.
We keep the parameters
\[
\beta:=4621/10000,\qquad c:=7/10000,\qquad \delta_*:=5\cdot10^{-10}.
\]

\begin{lemma}\label{lem:int-select}
Fix a positive integer $C$. Let $L\ge2$ and let $f$ be an integer in
$[L^{49/100},L^2]$. Given $f$ pairs of integer matrices of shapes
$L\times d$ and $d\times L$ with $1\le d\le L^\beta$ and entries of
absolute value at most $L^C$, and at most $fL^{2-c}$ distinct requested
triples (product number, row, column), we can compute the requested
entries of the integer products deterministically in
$O_C(fL^{2-\delta_*})$ time with $O_C(\log L)$-bit words.
\end{lemma}
\begin{proof}
We construct the maps separately over each prime field used for reconstruction.

\paragraph{Codes over prime fields.}
Let $p$ be a prime. At a node of the tree in \cref{sec:types} with
dimension parameter $r\ge4$, use an extension field $F$ with
$u=p^e$ elements, with $e$ a positive multiple of $r$.
In this section $u,e$ are local code parameters. Such a field
exists by the argument of \cref{sec:code} applied to $X^u-X$ over
$\mathbb F_p$. The derivative is $-1$, and the $u$-th
power preserves sums by iteration of the $p$-th power, since
$p$ divides the intermediate binomial coefficients
$\binom pj$ for $0<j<p$. A basis of $F$ over
$\mathbb F_p$ has size $e$ by counting. Let
\[
s:=p^{e/r},\qquad D:=s(u-1),\qquad
P:=e u^r\binom{s+r-1}{r}.
\]

Use the derivative evaluations of \cref{sec:code}, now recording
each derivative in its $e$ prime-field coordinates. Each
individual coordinate is one slot. The proof of \cref{eq:zeros} uses
polynomial expansion and multiplicities over a field and applies
without change. The dimension over $\mathbb F_p$ is
$e\binom{D+r-1}{r}$. Thus \cref{eq:rate} still holds with
$C_r=r^2$ and $\varepsilon_r=1/(r(r+2))$, using
$P\le u^{r+2}$ as before.

The recovery argument \cref{eq:line} works over every field. For each
point $x$, the direction grids supply $(u/s)^{r-1}$
disjoint packets. Values in a packet yield the coefficients
of the directional polynomials by the same two interpolations.
All operations are $F$-linear before extraction of a chosen
coordinate, so each requested slot is recovered by an
$\mathbb F_p$-linear combination of the packet slots.
Its coefficients can also be found by solving for that slot
as a linear combination of the packet columns of the generator
matrix. This linear system is consistent by the recovery proof.

For $k>1$ labels choose $e$ minimal among the positive
multiples of $r$ with $P\ge2k$, and set
$L_\nu=\lceil P/k\rceil$ at the node $\nu$ under
consideration. Uniformly in $p$ and $k$,
\begin{equation}\label{eq:code-size}
2k\le P\le O_r(1)\,p^{r^2+r}k,\qquad
L_\nu\le O_r(1)\,p^{r^2+r}.
\end{equation}

Indeed, at the first possible $e=r$ we have
$P\le r p^{r^2+r}$, using $\binom{s+r-1}{r}\le s^r$.
On incrementing $e$ by $r$, the ratio of the new length
to the old one is at most $2p^{r^2+r}$, since $u$
increases by a factor $p^r$, $s$ by $p$, and each
factor $s+j$ in the binomial coefficient increases by a
factor at most $p$.

For sufficiently large $p$, \cref{eq:rate} gives dimension at least
$P/2\ge k$, so the systematic choice of $k$ pivots in
\cref{lem:code} is available. We can also keep exactly $J_\nu=\lfloor k^{1-3/r}\rfloor$
disjoint recovery sets. To see this uniformly, use
$k\le P\le e u^{r+1}$. The ratio of the number available
to $k^{1-3/r}$ is at least
\[
\frac{u^{(r-1)^2/r}}{(e u^{r+1})^{1-3/r}}
=\frac{u^{4/r}}{e^{1-3/r}},
\]
which tends to infinity since $u\ge p^r$ and
$e\le\log_2 u$. In particular
$\log J_\nu=(1-3/r)\log k+O(1)$. For $k=1$
use the identity as in \cref{lem:sep}.

The separation \cref{eq:separate} needs one change. For piece $i$ and
recovery set $j$ of pivot $i$, if a slot has recovery
coefficient $c_v\in\mathbb F_p$, multiply the first reader
variable in that slot by $c_v$ when sending it to copy
$(i,j)$, and send the second reader variable to copy
$(i,j)$ with coefficient one. Zero coefficients and unused
slots may send both reader variables to zero. Both maps
remain monomial, by disjointness of packets for the same
pivot and of reader lists across pieces. The shared variable
uses the full prime-field encoding. Summing over the slots
recovers the desired coefficient because the product of
the two reader scalars is $c_v$. This proves \cref{eq:separate} over
$\mathbb F_p$.

\paragraph{Type length and padding.}

Keep the rational distribution and $b=48$ from \cref{sec:law}, and let
\[
\theta:=9\cdot10^{-7},\qquad \mu:=10^{-10},\qquad
\rho:=9\cdot10^{-11}.
\]

The seed \cref{eq:seed} with its minus sign has the same leading
coefficient in every characteristic. All completion weights
are integer exponents of the formal parameter. The argument
projecting to fixed output weight is unchanged. The tree
steps and the repetition with retained nonincident labels
therefore give \crefrange{eq:types}{eq:dimensions} over $\mathbb F_p$, except that
the bound on $L_*$ in \cref{eq:types} must account for $p$. Use
$r_\nu=r_i=1000$ at every nonincident node and
$r_\nu=r_o$ at every incident node. For fixed $r_o$
let
\[
\Lambda:=\sum_{\nu}(r_\nu^2+r_\nu),
\]
summing over the finite tree's nonterminal nodes. By \cref{eq:code-size}
\begin{equation}\label{eq:overhead}
\log L_*\le \Lambda\log p+O(1).
\end{equation}

The constant depends on the fixed tree and dimensions.

Let $C_0$ be a fixed positive integer multiple of every
leaf probability denominator, to be chosen large. Take $n:=C_0\lceil\log_2 p\rceil$.
Here $n$ is the type length in \cref{sec:types}. As $p$ grows, the
multinomial estimates in \cref{eq:types} apply on these multiples.
The estimates for the $J_\nu$'s give precisely the three
asymptotics in \cref{sec:parameters} for $\log A,\log B,\log G$,
including the $O(\log n)$ errors. In particular
$\log A=\Theta(\log p)$ for any fixed choices of the
parameters, and the limiting ratios for the dimensions
are unchanged.

\Crefrange{eq:rank}{eq:weight} still apply with the new $L_*$.
For \cref{eq:slots} in particular, the inequality
$P_\nu^{1-\varepsilon_{r_i}} k_\nu^\theta \le P_\nu\le k_\nu L_\nu$ uses only
$\theta<\varepsilon_{r_i}$
and $k_\nu\le P_\nu$. It requires no constant bound on the
ratio $P_\nu/k_\nu$. The coefficient extraction is over
the prime field throughout. Writing $s_i$ for the
number of nonzero output coefficients of rank term $i$,
\cref{eq:moment,eq:weight,eq:overhead} now give
\begin{equation}\label{eq:prime-moment}
\limsup_{p\to\infty}
\log_A\left(\frac{\sum_i s_i^\theta}{G}\right)
\le
\frac{2\left(1+1/a+289\theta^2/(8\log 2)
+\Lambda/(C_0 b)\right)}{1-3/r_o}.
\end{equation}

Indeed, $n\ge C_0\log p/\log 2$, so the extra term from
$\log L_*$ in the numerator before dividing by $1-3/r_o$
is at most $2\Lambda/(C_0b)$ in the limit.

We have $289\theta^2/(4\cdot .69314)<\rho$. Choose
$r_o$ and the repetition count $a$ large enough that the
right hand side of \cref{eq:prime-moment} without the term involving $\Lambda$
is strictly less than $2+\rho$, and that the limiting
$\log_A G$ is strictly less than $.49$. Next choose
$C_0$ sufficiently large, still a multiple of the denominators,
so that the full right side of \cref{eq:prime-moment} is below $2+\rho$.
For example one may use $r_o=a=10^{13}$ and take $C_0$
to be any such multiple at least $10^{15}(\Lambda+1)$.
The limiting inner ratio exceeds $.4636\cdot .997>.4622$.
The choices can be made by rational comparisons using
$\log2>.69314$ and \cref{eq:entropy}.
Consequently, for all sufficiently large primes, discarding
zero terms gives the uniform bounds
\begin{equation}\label{eq:prime-base}
A\ge2,\quad B\ge A^{2311/5000},\quad G\le A^{49/100},
\qquad R_0\le\sum_i s_i^\theta < P_0 A^\rho,
\qquad P_0=GA^2.
\end{equation}

\paragraph{Constructing the decomposition in time polynomial in the prime.}

All constants in this section are independent of $p,L$.
The tree and its alphabets are fixed, and $n=O(\log p)$.
Enumerating length-$n$ words over any of these fixed alphabets
takes polynomial time in $p$, including filtering by counts.
In particular the node sizes $k_\nu$ are polynomial in $p$.
By \cref{eq:code-size} so are the code lengths $P_\nu$. Since
$p^{e r}\le P_\nu$, each extension degree $e$ is bounded
by a fixed constant. The search for $e$ can therefore use
successive multiples of $r$ with the exact integer length test.

For an explicit field representation, take the vector space
$\mathbb F_p^e$ and enumerate the $p^{e^3}$ lists of
structure constants for bilinear multiplication in its
standard basis. Check the field identities by testing all
vectors, pairs and triples as needed, including a nonzero
multiplicative identity and inverses of all nonzero vectors.
All of these loops have size polynomial in $p$. A successful
table exists by the construction using the roots of $X^u-X$. Its scalar
embedding sends $c$ to $c$ times the multiplicative
identity, so the given vector-space coordinates indeed give a
basis over the prime field. With this table all derivative
evaluations can be generated explicitly by polynomial expansion
on monomial inputs with basis coefficients. For example, compute
binomial coefficients by Pascal's recurrence modulo $p$ to
keep scalar entries small. The number of
monomials, code coordinates, field elements and recovery
sets is polynomial in $p$. Gaussian elimination over
$\mathbb F_p$ gives the independent columns, the systematic
map and the linear recovery combinations. Field arithmetic and
inversion, even by trial where necessary, take polynomial
time in $p$.

The original seed tensor power and its rank labels have
cardinalities bounded by a fixed constant to the power $n$,
so are polynomial in $p$. There are only constantly many
nodes and repetitions. Each tensor dimension, rank-list length,
prefix count, and auxiliary product of sizes is polynomial
in $p$, since it is a product of constantly many such
quantities. One may form the restrictions as dense matrices,
enumerating the block labels and their admissible words as in
\cref{sec:types}. Forming their tensor products and compositions and
extracting the polynomial coefficient as in \cref{sec:rank} take
polynomial time in $p$, even by direct loops over all
array entries. The coefficient degree is $O(n)$ with a
fixed constant. This is a construction algorithm, so no
search over arbitrary rank decompositions of growing size
is needed.

\paragraph{Selecting entries with growing bases.}

Use primes $p\le U=\lceil\log_2(L+2)\rceil^2$
sufficiently large for \cref{eq:prime-base}. Every polynomial in $p$ is
then polylogarithmic in $L$. In the proof of \cref{lem:select}, use $P=P_0$
and take the support matrix of the field output map for
the zero-one matrix in \crefrange{eq:row-weight}{eq:states}. When actually evaluating
the decoder, use the original field coefficients, including
their signs. Only the traversal and its cost use the
support matrix. The flattening lower bound, digitwise
encoding, shifts, and state count use only the field
identities and the support, so work without change.

To bound the rounding error, let
$T_0:=10^{12}R_0$, rounding $s_i^{\theta-1}$ upwards
to a multiple $\sigma_i$ of $1/T_0$. Then
\[
\sum_i s_i\sigma_i
\le \sum_i s_i^\theta + R_0 P_0/T_0
< P_0 A^\mu.
\]

Indeed, $A^\mu-A^\rho\ge(\mu-\rho)\log 2>10^{-12}$
by $A\ge2$ and $\exp(t)\ge1+t$.
The rounding uses exact integer powers with the fixed
rational exponent and binary search, also when the power
is negative, by moving positive powers to the opposite
side of the comparison. The strict final inequality can
be tested directly by clearing denominators.

Let $k$ be the tiling exponent in \cref{lem:select}. We have
$\log A=\Theta(\log p)$, $k=O(\log L/\log p)$,
and $\log A=O(\log\log L)$, uniformly in the primes
used. The padding condition $B^k\ge d$ still holds for
large $L$, because
\[
\log B^k\ge(2311/5000)((1-\lambda)\log L-\log A),
\qquad (2311/5000)(1-\lambda)>\beta .
\]

Here $\lambda:=1/10000$ as in \cref{sec:select}. All base numbers
and $T_0$ have $O(\log p)$ bits. Thus products of
$k$ shift weights with common denominator $T_0^k$
and sums over at most $fL^2\le L^4$ requests use
$O(\log L)$ bits, up to fixed factors. The same is
true of the digit indices and array addresses. The
$P_0$ choices per shift, the at most $R_0$ predecessors
per state, the work per digit transformation and the factor
from the last padded bands are now polylogarithmic in $L$.
In particular the tile count is
$\widetilde O(fL^{2\lambda})$. All bounds \crefrange{eq:encoding}{eq:states}
hold with at most polylogarithmic extra time. The strict
slack $c\theta-\mu=5.3\cdot10^{-10}>\delta_*$
and $\lambda-\mu>\delta_*$ absorb the extra factors,
including the number of primes.

\paragraph{Reconstruction and bounded input sizes.}

Every requested integer lies in
$[-L^{2C+1},L^{2C+1}]$. The product of all primes up
to $U$ after deleting any fixed finite initial interval
exceeds $2L^{2C+1}$ for large $L$. Here is an
elementary proof. Each $\binom Uj$ divides the least
common multiple of $1,\ldots,U$. Indeed its exponent at
prime $p$ is
\[
\sum_{i\ge1}\big(\lfloor U/p^i\rfloor-
\lfloor j/p^i\rfloor-\lfloor(U-j)/p^i\rfloor\big)
\le \lfloor\log_p U\rfloor
\]
by counting multiples of prime powers in factorials.
Each summand is zero or one. The largest binomial coefficient
is at least $2^U/(U+1)$, by their sum. Removing repeated
prime factors from that least common multiple loses a factor
at most $U^{\sqrt U}$, since they occur only at primes
at most $\sqrt U$. Deleting a fixed initial interval
loses at most a constant factor. The remaining base-two
logarithm is at least
$U-\log_2(U+1)-\sqrt U\log_2 U-O(1)$, which exceeds
$1+(2C+1)\log_2 L$ for sufficiently large $L$.

Trial division up to $U$ takes polylogarithmic time.
A fixed lower prime cutoff may be used. Equivalently,
attempt the construction at all primes and skip any failing
the finite dimension, code availability, padding or rounded
moment checks above. All sufficiently large primes pass for
large $L$. If the product of accepted primes is too small,
use elementary multiplication, a fallback needed only at
bounded $L$. Testing integer powers, including large fixed
exponents, takes only polylogarithmic time and a fixed
number of words per logarithmic-bit integer.

To reconstruct, maintain a representative $v$ modulo
the product $M$ already processed, initially zero modulo
one. For the next prime $p$, choose the unique
$t\in\{0,\ldots,p-1\}$ with $v+Mt$ equal to the
new residue modulo $p$. It exists uniquely since
$p\nmid M$, and can be found by testing all $p$
possibilities. Replace $v,M$ by $v+Mt,Mp$. The final
balanced representative is the desired integer by the
modulus bound. All intermediates have at most
$O(U\log(U+1))$ bits. Elementary multiword arithmetic
therefore takes polylogarithmic time per request, including
all primes and signed input reductions. Reducing the input
arrays for all primes costs
$\widetilde O_C(fL^{1+\beta})$. Writing all answers and
reconstructing them costs $\widetilde O_C(fL^{2-c})$.
Since $1+\beta<2-\delta_*$ and $c>\delta_*$, the reductions and
reconstruction fit the claimed time.
\end{proof}

\subsection{Dense integer multiplication}\label{sec:dense-int}

We turn the rank bound of \cref{lem:dense-exp} into a uniform algorithm
for multiplying integer matrices.
The parameter $U$ allows the entries to be larger than the matrices.

\begin{lemma}\label{lem:dense-int}
For every fixed rational $0<\eta<1/4$ and every fixed $C>0$,
one can multiply two $s\times s$ integer matrices with entries
of absolute value at most $U^C$, where $U\ge2$ and $1\le s\le U$,
in $\widetilde O_{\eta,C}(s^{9/4+\eta})$ deterministic time with
$O_{\eta,C}(\log U)$-bit words. Here $\widetilde O$ suppresses
powers of $\log U$.
\end{lemma}
\begin{proof}
By \cref{lem:dense-exp} and the infimum characterization of $\rho$
in \cref{sec:tensor}, there is a fixed positive integer $r$ for which
$M_2^{\otimes r}$ has rank at most $2^{r(9/4+\eta/2)}$. Thus for $b:=2^r$ the
tensor $M_b$ has a rational decomposition of length
$R\le b^{9/4+\eta/2}$. To obtain a suitable decomposition
uniformly, at stage $j\ge2$ test all such powers $b\le j$,
using coefficients whose absolute numerators and positive
denominators are at most $j$. Check all coefficients of the
identity after clearing denominators. Stop at the first success.
Test only stages with $j^{12}\le U$. If no stage succeeds, use
elementary multiplication. The fallback is confined to
bounded $U$. Indeed, the search terminates at a fixed finite
stage independently of $U$ once the stage cap is high enough.
A candidate has $O(j^5)$ rational coefficients. Even the product
of all denominators has $O(j^5\log j)$ bits. The arrays for
the enumerator and its checks have polynomial size in $U$, and
every tested stage is absolutely bounded in terms of $\eta$.
This justifies the constant search cost.

For implementation choose a common denominator $D$ of all three
coefficient maps of the base. Use integer maps scaled by $D$
on each mode. Pad to side $b^k$, where $k$ is least with
$b^k\ge s$. The tensor power algorithm with these integer maps
computes $D^{3k}$ times the desired product, so divide the final
entries exactly. If $C_0\ge1$ bounds all absolute row sums of
the two integer input maps and the integer output map, one digit
application grows the maximum absolute entry by at most $C_0$.
Before multiplication all entries are bounded by $C_0^k U^C$.
Throughout decoding the bound $C_0^{3k}U^{2C}$ suffices.
All have logarithmic bit length up to fixed factors. Bitwise
operations including the final divisions cost polylogarithmic
time. Since $R\ge b^2$ by flattening, the mixed arrays have
size at most $R^k$, as in the proof of \cref{lem:select}. Thus
$O(k+1)$ passes take the asserted time.
\end{proof}

For rectangular products, suppose that two dimensions are at most $N$ and
the third is at most $R\le N$. Divide the two larger indices into
blocks of length at most $R$. There are at most
$\lceil N/R\rceil^2$ products of side $R$, padding with
zeros. Where the middle dimension is partitioned, sum the
partial answers over its blocks. With polynomial-size entries
the values and sums still have logarithmic bit length.
This costs $\widetilde O_\eta(N^2 R^{1/4+\eta})$ time,
including initialization, sums, and writing the results.

\section{Counting triangles deterministically}\label{sec:counts}

We first count common neighbors in graphs with at most $N$ vertices
and maximum degree at most $N^{5/8}$.
The main difficulty is that several different walks can contribute to a
single projected query. We choose the projections to bound the total
number of unwanted walks. We then identify every center responsible for
an excess contribution and subtract its full excess.

Let
\[
\beta:=4621/10000,\qquad c:=7/10000,\qquad
\delta_*:=5\cdot10^{-10},\qquad \gamma:=4\cdot10^{-10}.
\]
We use \cref{lem:int-select} with binary inputs and \cref{lem:dense-int} with
$\eta=1/100$.

\begin{itemize}
\item For $R^{49/100}\le f\le R^2$, take $f$ pairs of binary matrices of dimensions
$R\times r,r\times R$, $1\le r\le R^\beta$. For a common list of at most $R^{2-c}$
distinct positions, compute the entries of their ordinary integer products at those
positions in $\widetilde O(f R^{2-\delta_*})$ word time.
\item Compute ordinary integer products of square binary matrices of side $s$ in
$\widetilde O(s^{9/4+1/100})$ word time.
\end{itemize}

Both bounds include the construction of the maps and the input and
output operations. For nonnegative entries polynomially bounded in $N$,
we multiply each pair of bit planes and add the products with the
appropriate shifts. The extra factor is polynomial in $\log N$.

\subsection{Counting at the critical degree}

We state the counting algorithm for two incidence relations and a set
of queries. This formulation allows us to treat the two endpoints and
the middle vertex of a walk separately.

\begin{lemma}\label{lem:critical}
Let $N\ge2$, and let $Y,Z,W$ have at most $N$ elements each.
Let $A\subseteq Y\times W$, $B\subseteq W\times Z$, and
$H\subseteq Y\times Z$ be explicit simple relations. Each degree of
$A$ and $B$ on either side is at most $D:=N^{5/8}$, and
$|H|\le N^{13/8}$. In deterministic time $O(N^{9/4-\gamma})$ we
can return, for every query $(y,z)\in H$, the exact number of
$w\in W$ with $(y,w)\in A$ and $(w,z)\in B$.
\end{lemma}
\begin{proof}
The three roles may be separate copies of common vertices. In a simple undirected
graph with at most $N$ vertices and maximum degree at most $D$, use both
orientations of all edges for each of $A,B$ and one orientation of each edge with
its original ID for $H$. The witness count for an edge is exactly the number of
triangles containing it.

\paragraph{Dimensions and a family of binary colorings.}

Let
\[
x:=\frac{13/8}{2-c}=\frac{16250}{19993},\qquad
y_0:=9/4-2x=\frac{49937}{79972}.
\]

Define $R$ and $\ell$ by rounding $N^x$ and $N^{y_0}$ up to powers of two,
respectively. Let $r:=\lfloor R^\beta\rfloor$ and define
\[
K:=256\ell,\qquad G:=64K,\qquad f:=2G,\qquad
L:=\lceil\log_2 N\rceil.
\]

For sufficiently large $N$ we have
\begin{equation}\label{eq:sizes}
\begin{gathered}
R\le N,\quad G\le N,\quad
N^{13/8}\le R^{2-c},\quad
R^{49/100}\le f\le R^2,\quad N/r\le2\ell .
\end{gathered}
\end{equation}

Indeed $49x/100<y_0<\min(1,2x)$, and
$y_0+x\beta-1=3/159944>0$. The fixed-power choices and tests use integer comparisons
after raising to fixed powers. One may test \cref{eq:sizes} directly and check all
queries by scanning adjacency lists when any test fails. Those input sizes are
bounded by a constant. Sort adjacency lists once for the later membership tests.

We construct a family of $\operatorname{polylog}(N)$ binary colorings
of any universe of size at most $N$ such that every pair of distinct
elements agrees on at most a fraction
\[
\alpha:=(1+\varepsilon)/2,\qquad
\varepsilon:=1/(8L)
\]
of the colorings. We use averages only to bound the cost achieved by
a deterministically chosen member of the family. For $0\le j\le L$ we have
$\alpha^j\le 2/2^j$, since $(1+\varepsilon)^L\le\sum_{i\ge0}(L\varepsilon)^i\le2$ by
the binomial expansion.

For the construction let $Q:=2^d$ be the smallest power of two with $Q\ge L/\varepsilon$.
Use identifiers starting at zero on each of the three sets. Regard these distinct
$L$-bit identifiers as polynomials of degree less than $L$ with those binary
coefficients in $\mathbb F_Q$. For each evaluation point $a$ in the field and each
binary vector $b$ of length $d$, color by the binary inner product of $b$ with the
bit vector of the polynomial value at $a$. Two different polynomials agree at at
most $L-1$ points by the univariate root bound. At every other point the colors
agree for exactly half the vectors $b$, by pairing vectors differing in a coordinate
of unequal values. This proves the bound.

We can construct $\mathbb F_Q$ in time polynomial in $Q$. The
splitting-field argument of \cref{sec:code} applied to $X^{2^d}-X$
gives a field of binary dimension $d$. Some element has minimal polynomial of degree
$d$ over the binary field. Indeed, the powers of any element are linearly dependent
by degree $d$. Its monic minimal polynomial is irreducible, since a factorization
would supply a smaller vanishing polynomial. If its degree is $e<d$, the element
lies in a field of size $2^e$, obtained by evaluation of the quotient by that
polynomial. It then satisfies $X^{2^e}=X$, since multiplication by any nonzero
element permutes the nonzero elements and preserves their product up to its
$(2^e-1)$-st power. There are at most $\sum_{e=1}^{d-1}2^e<2^d$ roots of all these
equations together. Thus a monic irreducible polynomial of degree $d$ can be found
by trying all monic binary polynomials of that degree and testing divisibility by
all monic polynomials of smaller positive degree. Use arithmetic modulo the
resulting irreducible polynomial. All $Q^2$ colorings can now be generated in
$\widetilde O(N)$ time.

\paragraph{Bounding the number of walks with incorrect endpoints.}

The algorithm works in rounds, retaining a list $U\subseteq H$ of unresolved
queries. Let $q:=|U|$ and suppose $q>0$. A walk consists of $(y',w)\in A,(w,z')\in B$.
For maps $h$ on $Y$ and $k$ on $Z$ let
\[
F(h,k):=\sum_{(y,z)\in U}\ \sum_{(y',w)\in A,\,(w,z')\in B}
[h(y')=h(y)] [k(z')=k(z)].
\]

An indicator in brackets is one if its condition holds and zero otherwise. Let $0$
denote a constant map and $1$ the identity map on the appropriate side. We will
choose $h,k$ with codomain $\{0,\ldots,R-1\}$ satisfying
\begin{equation}\label{eq:walks}
F(h,k)-F(1,1)\le 8q\ell.
\end{equation}

The difference counts all walks contributing at a projected query whose original
endpoints differ from that query in at least one coordinate.

An evaluation of $F(h,k)$ when the first range has size at most $R$ and the second
at most $N$ takes $\widetilde O(N^2R^{1/4+1/100})$ time. Compress the first relation
by counting its incidences at each pair $(h(y'),w)$, and the second at each
$(w,k(z'))$. Multiply these arrays over the integers and sum the entries at the
projected query pairs, retaining multiplicities. By \cref{lem:dense-int}, blocking
the two dimensions of size at most $N$ into parts of size $R$ uses $O((N/R)^2)$
square products of side $R$, including padding. Summing the partial outputs and
building the arrays also fits the bound.

Let $s:=\log_2 R$ and $p:=\alpha^s$. First build $h$ one bit at a time from the
constant map, minimizing at each step $J(h):=p F(h,0)+(1-p)F(h,1)$ over all possible
new bits in the family. Given the previous bits, the average after one more bit is
at most $\alpha J(h)+(1-\alpha)J(1)$. Indeed walks with $y'=y$ are retained and the
other currently matching pairs survive on at most a fraction $\alpha$. Iterating
this inequality for the minimizing choices yields
$J(h)\le p J(0)+(1-p)J(1)$. The value $J(1)$ is only an analysis term. All evaluated
maps have first range at most $R$. The rational $p$ has $O(L\log L)$ bits in
numerator and denominator, so comparisons cost polylogarithmic time.

Now fix $h$ and choose $k$ analogously, minimizing $F(h,k)$ at each bit. We obtain
$F(h,k)\le pF(h,0)+(1-p)F(h,1)=J(h)$.
Expanding $J(h)\le pJ(0)+(1-p)J(1)$ gives
\[
\begin{aligned}
F(h,k)-F(1,1)
&\le p^2 F(0,0)+p\bigl(F(1,0)+F(0,1)\bigr)\\
&\le q(4ND^2/R^2+4D^2/R)\le 8q\ell .
\end{aligned}
\]

Here $p\le2/R$, there are at most $ND^2$ walks overall and at most $D^2$ at any
given endpoint, and $R\le N$, $ND^2/R^2\le\ell$. This proves \cref{eq:walks}.

\paragraph{Identifying the centers that need correction.}

Let $a_{iw}$ and $b_{wj}$ denote the unthresholded counts of incidences at $(i,w)$
and $(w,j)$ under the chosen projections. Use one more dense product to obtain
\[
P_{ij}:=\sum_w a_{iw} b_{wj}.
\]

For each query $e=(y,z)\in U$, let $i:=h(y)$ and $j:=k(z)$. Define
\[
d_{e,w}:=a_{iw} b_{wj}-[(y,w)\in A][(w,z)\in B],\qquad
E_e:=\{w:d_{e,w}>0\}.
\]

The nonnegative integer $d_{e,w}$ counts the walks at this center that project to
the query but disagree with at least one original endpoint. In particular, $E_e$ can
include an actual witness if additional walks at that center have the wrong
endpoints. By \cref{eq:walks},
\begin{equation}\label{eq:excess}
\sum_{e\in U}|E_e|\le\sum_{e\in U,w} d_{e,w}\le8q\ell.
\end{equation}

The desired answer is exactly
\begin{equation}\label{eq:correct}
P_{ij}-\sum_{w\in E_e}d_{e,w}.
\end{equation}

We next obtain the required correction lists without knowing any true counts in advance.

Give the vertices on each endpoint side distinct $L$-bit identifiers.
Form classes indexed by a side, a bit position, and a bit value. A query
belongs to a class if its endpoint on the specified side has the specified
value at that position. In each class remove the incidences at vertices of
that side having that value, leaving the opposite bit value. Keep all
incidences of the other relation. Compress both relations by $h,k$ and
replace each compressed count by its indicator of being positive.
Let $A',B'$ be the resulting binary arrays for the class. For each query
$e$ in the class define its center list by $S_e:=\{w:A'_{iw}=B'_{wj}=1\}$.
The notation $S_e$ refers only to the class currently being processed.

Each such list lies in $E_e$, since every center in it supplies a walk with a
different bit on the chosen side. Conversely, every center in $E_e$ supplies a wrong
walk with some differing endpoint bit and occurs in the corresponding list. Hence
the union of these lists for $e$ is exactly $E_e$. A center can occur in several
lists. Deduplication is by center identifier, and \cref{eq:correct} uses its full
multiplicity correction exactly once.

Use dense products $A'B'$ to get all list sizes in the $4L$ classes. Defer a query
to the next round if any of its lists has size greater than $K$. By \cref{eq:excess}
at most $8q\ell/K=q/32$ queries are deferred, since each has $|E_e|>K$. For all
remaining queries every required list has size at most $K$. This holds even when the
actual number of witnesses is very large.

\paragraph{Recovering the correction lists.}

Work on one class at a time, skipping deferred queries. For each query $e$ in the
class keep a list of already recovered elements of $S_e$, initially empty. The total
of the list sizes in the class is at most $Kq$. Let $U_e$ be the set of elements of
$S_e$ still missing from the list. We know $|U_e|$ by subtraction.

For a grouping $b$ of $W$ into at most $G$ groups we can obtain all counts
$c_{e,i}:=|\{w\in U_e:b(w)=i\}|$ and all sums of the distinct integer identifiers of
those centers. First obtain these quantities for $S_e$ and then subtract the
contributions of the currently stored lists directly. To compute the counts and sums
for $S_e$, split each group into chunks of size at most $r$. The number of chunks is
at most $G+N/r\le2G=f$.
One product of the restricted arrays $A',B'$ for each chunk gives all the required
counts, using the actual centers as inner positions and padding by zeros.
Multiplying each column of the left array by the corresponding center identifier
gives the sums. Use bit planes for these weights. Use the common request set of
projected query pairs in this class, deduplicated by sorting. It has size at most
$R^{2-c}$. Pad the batch by zero products up to $f$ and apply \cref{lem:int-select}.
Add the chunk answers back into their groups and restore links to every original
query, including all queries with the same projected pair. This entire computation
takes
\begin{equation}\label{eq:recover}
\widetilde O\bigl(f(R^{2-\delta_*}+Rr+q)+N^2\bigr).
\end{equation}

This includes writing the padded arrays, scanning the lists and forming all count tables.

Build $b$ with $\log_2 G$ successive bits by minimizing at every step
\[
\Phi(b):=\sum_{e,i} c_{e,i}\cdot(c_{e,i}-1)
\]
over all next bits in the family of binary colorings with agreement at most
$\alpha$. The objective counts ordered pairs of distinct unrecovered centers still
together. For every bit the average new objective is at most $\alpha$ times the
previous one. Consequently, at the end,
\[
\Phi(b)\le\frac{2}{G}\cdot\left(\sum_e |U_e|\cdot(|U_e|-1)\right)
\le\frac{2K}{G}\cdot\left(\sum_e |U_e|\right)
=\frac1{32}\cdot\left(\sum_e |U_e|\right).
\]

For every count equal to one, recover the unique identifier from its sum and append
it to the query's list. Counts in different groups cannot recover the same center.
In every group of size $c_{e,i}\ge2$, the remaining number of centers is bounded by
$c_{e,i}(c_{e,i}-1)$. Hence after these appends at most one thirty-second of the
previously unrecovered centers remain, counting across all queries. Build a new
grouping on the residual lists and repeat. There are at most $qN$ elements
initially, so $O(\log N)$ passes suffice for exact recovery. A deterministic cap of
$\lceil\log_2(qN+1)\rceil+1$ passes suffices. All subtractions are from exact
integer counts and sums.

\paragraph{Finishing a round and bounding the running time.}

For each nondeferred query, merge all its recovered lists by sorting and remove
repeated center identifiers. For every remaining center look up $a_{iw},b_{wj}$ and
the two original incidences using the sorted lists. Compute \cref{eq:correct} and
finalize that query. There are $O(LKq)$ list records before deduplication. Use the
deferred queries alone as $U$ for the next round and recompute the endpoint maps.
The original capacity and dimension parameters stay fixed. At most one thirty-second
of the previous queries remain each time, so after $O(\log N)$ rounds all answers
have been computed.

The number of evaluations of $F$ and the number of batches in \cref{eq:recover}
are polylogarithmic in $N$, including the searches over colorings, bit
classes, recovery passes, and rounds. Sorting, maintaining query identifiers,
and evaluating \cref{eq:correct} fit in \cref{eq:recover} up to logarithmic factors.
Counts, sums
of identifiers, and objectives are polynomially bounded integers. The
rational comparisons for $J(h)$ use a polylogarithmic number of bits.
The total time is
\[
\widetilde O\bigl(N^2 R^{1/4+1/100}
+ f(R^{2-\delta_*}+R^{1+\beta}+N^{13/8})\bigr).
\]

The exponent of $N^2R^{1/4+1/100}$ is $2+.26x=9/4-3093/79972$.
Since $13/8=x(2-c)$, the exponents of $fR^{2-\delta_*}$,
$fR^{1+\beta}$, and $fN^{13/8}$ are $9/4-x\delta_*$,
$9/4-x(1-\beta)$, and $9/4-xc$, respectively. All four exponents
are strictly less than $9/4-\gamma$, since in particular
$x\delta_*>4\cdot10^{-10}$. The strict inequalities absorb the
logarithmic factors.
\end{proof}

\subsection{Proof of the main theorem}\label{sec:finish}

We use two degree thresholds to separate the triangles counted by
enumeration from those counted by dense multiplication. The remaining
graph satisfies the degree bound in \cref{lem:critical} after padding.

\mainresult*
\begin{proof}
We use a word RAM with $O(\log(n+m))$-bit words. The input is an edge list
or adjacency lists in $O(n+m)$ words with word-sized vertex identifiers.
We may assume $m\ge3$, since smaller graphs contain no triangles.
Read the input once and keep only vertices incident with an edge.
Sort the $O(m)$ endpoint names and assign the active vertices distinct
identifiers in $\{1,\ldots,2m\}$. For adjacency lists, sort the
records by unordered endpoint pair to match the two occurrences
of each edge. Retain the original edge order and initialize one counter
per edge. A sorted table of unordered pairs gives the counter index of
an edge in $O(\log m)$ time by binary search. Reading and indexing the
input take $O(n+m\log m)$ time.

With $\gamma=4\cdot10^{-10}$ as in \cref{lem:critical}, let
$\delta:=\gamma/100$ and $\eta:=\delta/8$. Define the degree thresholds
$L:=m^{5/13-\delta}$ and $H:=m^{5/13+10\delta}$.
We compare degrees with these thresholds by raising integers to fixed
powers. Each comparison uses a constant number of words and at most
polylogarithmic time. Let $S$ and $W$ be the sets of vertices of
original degree greater than $L$ and $H$, respectively. Since the sum
of the degrees is $2m$, we have $W\subseteq S$ and
\[
M:=|S|\le 2m^{8/13+\delta},\qquad
K:=|W|\le 2m^{8/13-10\delta}.
\]

\paragraph{Triangles meeting a vertex outside $S$.}
For each active vertex $v$ of degree at most $L$, enumerate the
unordered pairs of its neighbors and test whether each pair forms
an edge. For each triangle found at $v$, increment all three edge
counters if $v$ has the smallest identifier among the vertices of
the triangle outside $S$. Every triangle meeting a vertex outside
$S$ contributes once to each of its three counters. The sum of the
squared degrees of the vertices outside $S$ is at most $2mL$,
so the enumeration takes $O(mL\log m)$ time.

\paragraph{Triangles in $S$ meeting $W$.}
Skip this step if $K=0$. Otherwise let $A$ be the adjacency matrix
of the subgraph induced by $S$. For each pair of subsets $P,Q\subseteq S$, let
$A_{P,Q}$ denote the submatrix on rows $P$ and columns $Q$.
Compute the integer products $A_{S,W}A_{W,S}$ and $A_{W,S}A_{S,S}$.
For each edge with both endpoints in $S$, add one entry to its counter.
If an endpoint lies in $W$, orient the edge from such an endpoint and
use the entry of $A_{W,S}A_{S,S}$, which counts all common neighbors
in $S$. Otherwise use the entry of $A_{S,W}A_{W,S}$, which counts
only common neighbors in $W$. In either case we count exactly the
triangles containing the edge that lie in $S$ and meet $W$.

By the rectangular multiplication bound in \cref{sec:dense-int} with
$U:=2m$, the two products take $\widetilde O_\eta(M^2K^{1/4+\eta})$
time, including the sums over blocks of the middle index of
$A_{W,S}A_{S,S}$. Since $\eta=\delta/8$, the exponent of $m$ satisfies
\begin{equation}\label{eq:dense-cost}
2(8/13+\delta)+(1/4+\eta)(8/13-10\delta)
\le 18/13-\delta/2+(8/13)\eta
<18/13-2\delta/5.
\end{equation}

\paragraph{Triangles in $S\setminus W$.}
Let $N:=\lceil2m^{8/13+16\delta}\rceil$. Since $M\le N$, we can pad
the graph induced by $S\setminus W$ to $N$ vertices with isolates.
Its maximum degree is at most $H\le N^{5/8}$, so it has at most
$N^{13/8}/2$ edges. Use both orientations of every edge in each
incidence relation of \cref{lem:critical} and one orientation per edge
as a query. Add the returned counts to the original counters.
Every common neighbor in the padded graph gives a triangle in
$S\setminus W$, and each such triangle contributes once to the count
of each of its edges. Constructing the padded graph takes $O(N+m)$
time. The call to \cref{lem:critical} takes $O(N^{9/4-\gamma})$ time,
and $\gamma=100\delta$ gives
\begin{equation}\label{eq:critical-cost}
(8/13+16\delta)(9/4-\gamma)
\le 18/13+36\delta-(8/13)\gamma
<18/13-2\delta/5.
\end{equation}

The three classes partition the triangles. Return the counters in
input order. Each counter is bounded by the number of active vertices.
Since $mL=m^{18/13-\delta}$, \cref{eq:dense-cost,eq:critical-cost}
give a total time of $O(n)+\widetilde O(m^{18/13-2\delta/5})$.
Absorbing the logarithmic factors and using $\delta/4=10^{-12}$ yields
$O(n+m^{18/13-10^{-12}})$.
\end{proof}

\appendix

\section{Online queries for a single product}\label{sec:online}

The algorithm of \cref{lem:select} chooses its shifts from a list of
requests. For a single product, we can instead preprocess a fixed family
of shifts that covers all queries. We reuse each nonincident label for
a fixed number of repetitions before keeping it as a batch index.

For the distribution in \cref{eq:entropy}, let $\alpha_*:=2H/(b\log 2)$, so
$.4636<\alpha_*<.4638$.

\begin{theorem}\label{thm:online}
For every fixed
$0<\beta<\alpha_*$ and $\gamma>0$ there is a fixed
$\eta>0$ and a deterministic word-RAM data structure for a pair
of explicit binary matrices of sizes $N\times d,d\times N$,
$1\le d\le N^\beta$. Preprocessing, including reading the
matrices, takes $O(N^{2-\eta})$ time and space. Subsequently,
a requested entry of their product over $\mathbb F_2$ is
returned exactly in worst-case $O(N^\gamma)$ time. The
addresses and word length are $O(\log N)$ bits. No
requests need to be known at preprocessing time.
\end{theorem}
\begin{proof}
We first choose a finite decomposition, then describe preprocessing and the query algorithm.

\paragraph{Requirements on the finite decomposition.}

By rational slack it suffices to take rational $\beta,\gamma$
with $0<\gamma<1$. Choose a rational $0<\lambda<1$
such that $(1-\lambda)\alpha_*>\beta$. Let
$\zeta:=\min(\lambda,\gamma)$.
We construct finite integers $A\ge2,B,G$ and a binary rank
decomposition of $G$ independent products of shape
$(A\times B)(B\times A)$, with output matrix $C$ having
$P=GA^2$ rows and $R$ columns. Let $s_i$ denote the support
size of column $i$ of $C$, discarding zero terms so that
$s_i\ge1$. For a rational $0<\theta<1$ and $u=\zeta\theta/16$
we will have
\begin{equation}\label{eq:online-base}
\begin{aligned}
&(1-\lambda)\log_A B>\beta,\qquad
G<A^{\lambda/8},\\
&\sum_{i=1}^R s_i^\theta<P A^u,\qquad A^u>2.
\end{aligned}
\end{equation}

The algorithm will use \cref{eq:online-base} without any further assumption on
the distribution of support within the columns.

\paragraph{Retaining fewer nonincident labels.}

Keep the notation of \crefrange{eq:separate}{eq:tree} and the code of \cref{lem:code}.
Choose an integer
$q\ge1$ with $.49/q<\lambda/8$, and the nonincident
dimension $r_i\ge4$ sufficiently large that $(1-\lambda)(1-3/r_i)\alpha_*>\beta$.
The incident dimension $r_o$ will be taken large later. Let
the repetition number $a$ be a positive multiple of $q$.
At incident nodes keep the original rule in \cref{eq:repeat}, carrying
$D_{k_I}$ through all $a$ repetitions, then keeping only
one final copy. For nonincident nodes reuse $D_{k_M}$ through
each consecutive group of $q$ repetitions and keep its final
value as an independent batch index. Different groups start
with independent copies. This yields the restriction
\begin{equation}\label{eq:online-tree}
\begin{aligned}
&D_{k_I}\otimes D_{k_M^{a/q}}
\otimes (D_{L_*}\otimes T^{\otimes n})^{\otimes a}\\
&\qquad\longrightarrow
D_{k_M^{a/q}}\otimes
(J_{XY}(e)\otimes J_{XZ}(f)\otimes J_{YZ}(h_*))^{\otimes a}.
\end{aligned}
\end{equation}

To obtain \cref{eq:online-tree}, apply \cref{eq:tree} one repetition at a time, with
all untouched factors and all previously obtained dot indices
preserved. After tensoring with its input interchange the
parameters are
\[
A:=(ef)^a,\qquad B:=h_*^{2a},\qquad
G:=k_M^{2a/q}.
\]

Some details of the chosen maps will matter. For a node with
$k=k_\nu$, use the same enumeration of its auxiliary slots
$(v,l)\in[k]\times[L_\nu]$ in every prefix block, and the same
pivots indexed by $[k]$. Enumerate the $k$ admissible child
words within each prefix block in a fixed order. The actual
words can depend on the prefix, but the index in $[k]$ is
always the pivot number. Keep these indices on all three lists,
with no permutations of them between repetitions. Thus the
diagonal index leaving this node in one repetition supplies
$v$ for this node in the next repetition of the same group.

\paragraph{Bounding the support moment.}

For one nonincident node $\nu$ in one group of $q$
repetitions, let $k:=k_\nu,L:=L_\nu$. There are $kL^q$
assignments of its original diagonal slots, which we denote by
$(v_0,l_1,\ldots,l_q)$. During the substitutions the
incoming slot at step $j$ is $(v_{j-1},l_j)$. At a
nonexceptional slot its $X$-map either contributes nothing
or gives one new index $v_j$, namely the number of the
pivot at this slot. This index is independent of the prefix.
For a fixed $l_j$, the resulting partial map
$v_{j-1}\mapsto v_j$ is injective since pivot positions are
distinct. Formally, define this partial map on pivot slots
whether or not the old $X$-coordinate of a particular term
survives the projections. Unused nonexceptional slots stop
the path. Call an assignment \emph{exceptional} if following these
partial maps reaches a first exceptional slot before stopping
or finishing. All other assignments are \emph{ordinary}.

Let $E_\nu$ be the number of exceptional slots in one
separation. For each fixed sequence $(l_1,\ldots,l_q)$ at
most $q E_\nu$ initial values $v_0$ can be exceptional,
since before the first such slot the maps are partial
injections. A union bound over the step of first occurrence
gives the claim. In particular we regard
the node's pivot number as a separate coordinate on each
side. Later nodes in that repetition preserve it, even
when they change their own labels conditional on its value.
This criterion uses only the original
diagonal slots of this node and group, even if substitutions
at other nodes have several branches. We have
\[
E_\nu\le C_{r_i} P_\nu^{1-\varepsilon_{r_i}}
=O_{r_i}(k^{1-\varepsilon_{r_i}}),
\]
where $P_\nu$ denotes the node's code length and
$\varepsilon_{r_i}=1/(r_i(r_i+2))$.
For $k=1$ the identity has no exceptional slots.

Bound the support of each rank term after the polynomial
coefficient extraction of \cref{sec:rank}
by the product of the following factors.

\begin{itemize}
\item For each of its $2a$ seed ranks of length $bn$ with bit
  weight $t$, include $\binom{t}{m}$, where $m=bn/2$.
  Discard zero terms, so $t\ge m$. This bounds its original
  support after the initial weight projection.
\item For each nonincident node and group in each half, include
  $k_\nu^q$ for an exceptional assignment and one otherwise.
  In an ordinary group, every substitution at this node is
  monomial or kills the coordinate. In an exceptional group,
  each of the $q$ substitutions can increase support by at
  most $k_\nu$, regardless of the earlier choices. At
  incident nodes all output substitutions are monomial.
\end{itemize}

These bounds hold even for branches created by other nodes,
since before a first exceptional step every surviving branch
has the same index at this node. Fix
$0<\theta<\min(1,\varepsilon_{r_i}/q)$. Over the $kL^q$
original choices of one group and node, the sum of the
$\theta$-powers of these support factors is at most
\begin{equation}\label{eq:groups}
kL^q+q E_\nu L^q k^{q\theta}
\le O_{q,r_i}(1)\,kL^q.
\end{equation}

All original indices in this count are separate. Sum over
the seed rank labels using $W_\theta$ of \cref{eq:weight}. Bound the
number of terms per original label in coefficient extraction
by $(D+1)^2$, where $D:=2\cdot a\cdot n\cdot d_0$ and $d_0$
is the leading order of the seed. The tree and $q,r_i,r_o,a$ are fixed while $n$
grows. Since each
$L_\nu=O(1)$, \cref{eq:groups} gives
\begin{equation}\label{eq:online-moment}
\sum_i s_i^\theta
\le O(1)(D+1)^2 k_I^2 G W_\theta^{2a}.
\end{equation}

\paragraph{Choice of constants.}

As in \cref{sec:parameters}, we have
$\log A=a n b(1-3/r_o)\log2+O(\log n)$ and
\[
\lim_n\log_A B=\frac{(1-3/r_i)\alpha_*}{1-3/r_o},\qquad
\lim_n\log_A G=\frac{\alpha_*}{q(1-3/r_o)}.
\]
We need the analogue of \cref{eq:weight} at smaller $\theta$. On
$[1/2,1]$ let $g(x):=x h(1/(2x))$, where $h$ is binary
entropy in natural logarithms as in \cref{sec:rank}. The function $g$
is continuous, $g(1/2)=0$, and $g\le\log 2$. Let
$\xi:=\zeta\log2/256$. Choose $0<d_0'<1/2$ such that
$g(x)\le\xi$ when $x\le1/2+d_0'$. For $x$ outside that
interval, $h(x)\le\log2-2(d_0')^2$, by the second derivative
bound in \cref{sec:rank}. For positive rational $\theta$ small enough
that $\theta\log2\le2(d_0')^2$, we have
\[
h(x)+\theta g(x)\le\log 2+\xi\theta
\qquad(1/2\le x\le 1).
\]

Choose such a $\theta$ with $\theta<\min(1,\varepsilon_{r_i}/q)$.
The binomial estimate from \cref{sec:rank} gives
$W_\theta\le(bn+1)\exp(bn(\log2+\xi\theta))$.
Then \cref{eq:online-moment} gives
\[
\begin{aligned}
\limsup_n \log_A\left(\frac{\sum_i s_i^\theta}{G}\right)
&\le \frac{2(1+1/a+\zeta\theta/256)}{1-3/r_o}.
\end{aligned}
\]

As $r_o$ and $a$ increase, the right side
tends to $2+\zeta\theta/128<2+u$.
Choose $r_o$
and a multiple $a$ of $q$ sufficiently large, then take
$n$ sufficiently large through multiples of the required
denominators. This establishes all strict inequalities of
\cref{eq:online-base} simultaneously.

This proof uses a single fixed decomposition. It can be hardcoded
independently of $N$. Alternatively the finite data can be
found effectively by dovetailing over positive
$A,B,G,R$, rational $\theta$, and binary coefficient maps.
Check all tensor entries and the strict
inequalities in \cref{eq:online-base}. We can certify the inequalities to increasing
accuracy by rational interval bisection and integer powers.
For instance, at stage $l$, test all descriptions with
length at most $l$ to precision $2^{-l}$ per rational power.
For any fixed valid strict witness this eventually suffices.
The computation of these fixed constants requires no data
depending on the matrix size and terminates in finite time.
In the search implementation one can cap the entire fixed search
at $N$ bit operations and $N$ bits of work space, using the
elementary product if it does not finish. Since the unbounded
search stops after some fixed number of steps, the fallback
applies at bounded sizes only. All constants can be enormous.

\paragraph{Encoding the inputs once per band.}

Let $k$ be the largest integer with $A^k\le N^{1-\lambda}$. Let $p:=A^k$ and define
\[
d':=B^k,\qquad h:=G^k,\qquad t:=\lceil N/p\rceil,\qquad
v:=\lceil t/h\rceil .
\]

For sufficiently large $N$, \cref{eq:online-base} gives
\[
d'\ge d,\qquad h\le N^{\lambda/8}\le t,\qquad
\frac{N^{1-\lambda}}{A}<p\le N^{1-\lambda}.
\]

For bounded smaller sizes the full elementary product suffices.
Pad the inner dimension to $d'$ with zeros. Partition rows
and columns into $t$ bands of length $p$, then partition
row bands into $v$ groups of $h$ bands. Fill missing entries
and bands by zero. A tile consists of one row group and one
column band. Apply the $k$-fold tensor power of the base
on that tile, with its $h$ product indices the row bands
of the group. The right matrix band is repeated identically
for all $h$ indices. This substitution preserves the
identity for independent input variables. There are
$T=vt$ tiles, with
\begin{equation}\label{eq:tiles}
N^2\le T P^k=vt h p^2\le8N^2,
\end{equation}
since $t\le vh\le2t$ and $t\le2N/p$.

We will use $P$ copies of these encodings with different
permutations. Identify the $P$ base output coordinates with
$[G]\times[A]\times[A]$, under componentwise cyclic addition.
For a fixed shift $z$ in this product, apply the same shift
to each of the $k$ output digits in every tile. This means
permuting the batch positions in each row group, the rows
inside each row band and the columns inside each column band.
The corresponding permutations of the two input lists produce
exactly this output permutation. Sharing across tiles is
preserved since the shift is global. The number $P$ of
shifts is a fixed constant.

For each shift, each left row group needs to be encoded only once, and each
duplicated right band only once. Both input transformations
are tensor powers of fixed $R$-by-$GAB$ matrices.
We have $R\ge GAB$ and $R\ge P$ by flattening at an
input or output mode. In each case distinct coordinates have
disjoint nonempty slice supports in the other two modes, while
one product term has matrix rank at most one in the flattening.
Thus applying input transformations one digit at a time gives
intermediate arrays of size at most $R^k$, at constant work
per entry up to logarithmic indexing costs. Since $s_i\ge1$,
\cref{eq:online-base} implies $R<P A^u$. Including reading the inputs and
preparing the padded copies, the cost is
\begin{equation}\label{eq:encode}
\widetilde O((v+t)R^k)
\le \widetilde O(t h p^{2+u})
\le \widetilde O(N^{2-\lambda+\lambda/8+u}).
\end{equation}

\paragraph{Precomputing the high-weight suffixes.}

For each shift and tile the pointwise products of its encoded entries
would give an array with $k$ rank indices. Applying the
output matrix $C$ in the first $k-l$ digits, leaving
the last $l$ rank indices fixed at a suffix $I$, would
give a vector indexed by $k-l$ output digits. Define
$w(I)$ as the product of the $l$ column sizes $s_i$ including
repetitions, with empty product one. Precompute and store
this vector whenever
\begin{equation}\label{eq:heavy}
w(I)\ge N^{\gamma/3}.
\end{equation}

For one fixed suffix, form the $R^{k-l}$ pointwise products
by reading the encodings at the appropriate indices, then
apply $C$ one digit at a time. The cost is
$\widetilde O(R^{k-l})$ because $P\le R$.
By \cref{eq:online-base} the number of suffixes of length $l$ satisfying
\cref{eq:heavy} is at most
\begin{equation}\label{eq:suffix}
N^{-\gamma\theta/3}\left(\sum_i s_i^\theta\right)^l
\le N^{-\gamma\theta/3}(P A^u)^l .
\end{equation}

One can enumerate them without reading all suffixes. Extend a
partial list of length $j\le l$ only if its weight times
$(\max_i s_i)^{l-j}$ reaches the threshold. Every expanded
list then has at least one qualifying completion, by repeating
a maximizer. For each depth there are at most as many expanded
lists as completed qualifying suffixes. At most $R$ children
are tested per expanded list, plus the root test. For each
length this costs a polylogarithmic factor per qualifying
suffix and one additional root test.

Summing over tiles and lengths using \cref{eq:tiles} and \cref{eq:suffix}, the
preprocessing for these vectors costs
\begin{equation}\label{eq:precompute}
\widetilde O\big(T+ T N^{-\gamma\theta/3}(P A^u)^k\big)
= \widetilde O\big(T+N^{2+u-\gamma\theta/3}\big).
\end{equation}

The threshold comparisons need only integer powers of
logarithmic-bit integers since all base sizes and exponents
are constant. The stored vectors and their suffix keys can
be sorted for binary search by merging sorted halves in
logarithmically many passes. All indices have
$O(\log N)$ bits with fixed constants. This also accounts
for space by the same bounds. Here $T\le t^2=O(N^{2\lambda})$.
The bounds in \cref{eq:encode,eq:precompute} are strictly subquadratic since
$u\le\lambda/16$, $u\le\gamma\theta/16$, and $\lambda<1$.

\paragraph{Worst-case query time.}

For a requested position find its tile and its $k$
unshifted output digits $x_1,\ldots,x_k$. Let
\[
F(x):=\max\left(1,\sum_{i:C_{xi}=1}\frac1{s_i}\right).
\]

Summing the inner sum over all $P$ rows counts each nonzero
column exactly once. The mean of $F$ is thus at most
$1+R/P\le 1+A^u\le A^{2u}$, by \cref{eq:online-base}. For each fixed digit
the shifts $z$ range over all possible rows once. Consequently
\[
\left(\prod_z\prod_{j=1}^k F(x_j+z)\right)^{1/P}
=\prod_{j=1}^k\left(\prod_z F(x_j+z)\right)^{1/P}
\le A^{2uk}.
\]

The bound $A^{2uk}$ follows from the arithmetic-geometric mean inequality,
obtained by applying the tangent-line upper bound for $\log$
at the arithmetic mean. Choose the shift minimizing the product
by trying all $P$ possibilities. The entries $F(x)$ are
fixed rational numbers, so products of $k$ of them require
only logarithmically many bits. Every suffix product for this
one shift is also at most $A^{2uk}$ since all factors are at
least one.

Use the chosen shifted encodings and shifted output digits.
Starting with the empty suffix, at each stage do the
following.

\begin{enumerate}
\item If \cref{eq:heavy} holds, read the precomputed value for this suffix
   and the remaining output prefix.
\item If all digits are already rank indices and \cref{eq:heavy} fails,
   read and multiply the two encoded input entries.
\item Otherwise replace the last remaining output digit $x$
   in turn by each rank index $i$ with $C_{xi}=1$.
   Sum the recursive results over $\mathbb F_2$.
\end{enumerate}

The recursion evaluates exactly the corresponding entry of
the tensor product decoder. At depth $l$, the rank suffixes
generated all lie in the product of the corresponding row
supports of $C$. The sum of their reciprocal weights is
at most $A^{2uk}$ because even the sum for the entire
Cartesian product is at most the corresponding suffix
product of $F$. Each
suffix that has not reached \cref{eq:heavy} contributes more than
$N^{-\gamma/3}$ to this sum. Thus there are at most $N^{\gamma/3}A^{2uk}\le N^{\gamma/3+2u}$
such suffixes. A suffix arises by a unique path, since the
order of the digits is fixed. At most $R$ children of each
such suffix are visited, including those stopping at \cref{eq:heavy}.
There are $k+1=O(\log N)$ levels. The entire query
takes $\widetilde O(N^{\gamma/3+2u})=O(N^\gamma)$ worst-case
time, including all indexing and lookups.
\end{proof}

\subsection{An explicit choice of parameters}

We specialize \cref{thm:online} to the inner dimension used for
selected entries in \cref{lem:int-select}. Let
\[
\begin{gathered}
\beta=.4621,\quad \gamma=\lambda=10^{-4},\quad
q=65536,\quad r_i=1000,\quad r_o=a=10^{20},\\
\theta=10^{-11},\qquad u=\zeta\theta/16=6.25\cdot10^{-17}.
\end{gathered}
\]

The integer $a$ is a multiple of $q=2^{16}$.
We have $q\theta<1/(1000\cdot1002)$,
$.49/q<\lambda/8$, and
$(1-\lambda)(1-3/r_i)\cdot .4636>\beta$.
To verify the moment at this explicit $\theta$, use
$1-\log\theta<30$ from $\log10<19/8$.
In the estimate of $W_\theta$ in \cref{sec:rank}, replace $17$ by $30$ and
$289/8$ by $900/8$. For $t'\le\theta$, the bound on
$\theta g(x)$ is $30\theta^2$. For $t'\ge\theta$,
the maximum of $-2(t')^2+30\theta t'$ is
$900\theta^2/8$. Since
\[
900\theta^2/8<\zeta\theta\log2/256,\qquad
\frac{2(1+1/a+\zeta\theta/256)}{1-3/r_o}<2+u ,
\]
the moment inequality of \cref{eq:online-base} follows. Both comparisons use only
the chosen parameters and $\log2>.69314$. Thus \cref{eq:online-base} holds for
sufficiently large type length. The exponents in \cref{eq:encode} and \cref{eq:precompute}
leave room for
\[
\eta=10^{-16}<
\min\{7\lambda/8-u,\ \gamma\theta/3-u,\ 2-2\lambda\}.
\]

Thus for $d\le N^{.4621}$ the data structure uses
$O(N^{2-10^{-16}})$ preprocessing time and space and answers each query
in $O(N^{10^{-4}})$ worst-case time.

\section{An explicit type length for every prime}\label{sec:explicit}

We verify a single formula for the type length in \cref{eq:types} and
\cref{eq:prime-moment} that
works for every prime $p$, including two. We use the parameters of
\cref{lem:int-select}. In this appendix logarithms have base two
unless written as $\ln$.

\subsection{Clearing denominators}

Use the conditional distribution of \cref{sec:law}. For each stage of size $b$, let
$P_b:=2^b\rho_b$ and $Q_b:=2^b-P_b$. The table gives the counts and $t_b$,
the denominator for the mixture at an inactive center, or one if
there is no such mixture.
\[
\begin{array}{@{}crrrrr@{}}
\toprule
b & 2&4&8&24&48\\ \midrule
P_b &1&7&175&5359375&151107883609375\\
t_b &1&3&7&1&8\\
\bottomrule
\end{array}
\]

Define
\[
D_0:=2^{48}\prod_{b\in\{2,4,8,24,48\}}
(P_b Q_b t_b)^{48/b}.
\]

A leaf probability is obtained by choosing the terminal color
with denominator $2^{48}$, then descending through $48/b$
copies at stage $b$. Each choice there is forced, is made with
probabilities given by the counts of a partition of $P_b$
or $Q_b$ output words, or uses the three-way mixture of
denominator $t_b$. The slot distributions are independent
conditional on that choice. Thus $D_0$ clears all probabilities.
Also $\log_2 D_0\le48+2\cdot5\cdot48+3(12+6+1)=585$.

Choose
\[
a=r_o=10^{13},\quad r_i=1000,\qquad
\ell:=\lceil\log_2 p\rceil,\quad n:=2^{1000}D_0\ell,\quad U:=48n.
\]

Here $n$ counts type positions. Then

$\log_2(n+1)\le1600\ell$, since $\ell\ge1$ and
$\log_2\ell\le\ell$. Contract unary nodes. All supported
choices have positive probability by the pattern counts and the
three mixtures. There are at most $3^{48}<2^{77}$ leaves, since
each of the 48 original support positions has three possibilities.
The number of internal nodes is smaller than the leaf count,
because a tree on $v$ vertices has $v-1$ parent-child edges
and each such node uses at least two of them.

\subsection{Code availability and overhead}

At any remaining internal node each of two children occurs at least
$T=n/D_0=2^{1000}\ell$ times. Fix the other positions and vary
the order of $T$ occurrences of each child, so
$k_\nu\ge\binom{2T}{T}\ge2^T$. The bound $\binom{2T}{T}\ge2^T$ follows by
multiplying $(T+j)/j\ge2$ for $1\le j\le T$.

Use the least extension degree from the proof of \cref{lem:int-select}.
At this node let $r:=r_\nu$, $u:=p^e$, and $s:=u^{1/r}$. Let $P$ be
the code length. Since $r+2<2^{44}$ and $u^{r+2}\ge P\ge2k_\nu$,
we have $X=\log_2 u\ge 2^{956}\ell$. This gives
$\log_2 s>2^{912}$, so $r^2/s<1/2$ and the rate bound supplies
the pivots. The lower bound $u^{4/r}/e^{1-3/r}$ on the ratio
of available packets to the required count exceeds one, since
$e\le X$ and $\log_2 X\le\sqrt X<4X/r$. For the first
inequality, the square root and logarithm agree at 16 and the
square root has larger derivative thereafter.

The extension degree $e=r$ gives $P\le r p^{r^2+r}$. Each
increment multiplies the length by at most $2p^{r^2+r}$.
By minimality this implies $L_\nu\le(5+2r)p^{r^2+r}$.
Consequently
\[
\log_2 L_* \le 2^{77}\big(46+(2^{88}+2^{44})\ell\big)
< 2^{167}\ell,\qquad \log_2 C_* < 2^{82}.
\]

The bound on $\log_2 C_*$ follows from \cref{eq:moment} and $1+1000^2<2^{20}$.

\subsection{Finite error bounds}

Let $h:=2H/(48\ln2)$ and $E:=2^{180}\ell$. We have
\begin{equation}\label{eq:factorial}
\begin{aligned}
\left|\log_2 k_I-U\right|&\le 2^{92}\ell,\\
\left|\log_2 k_M-hU/2\right|&\le 2^{92}\ell.
\end{aligned}
\end{equation}

Indeed, for $1\le j\le n$, the integral comparison in \cref{eq:types}
bounds the error of approximating $\log_2(j!)$ by
$j\log_2 j-j/\ln 2$ by $2+\log_2(n+1)$.
There is one numerator factorial per internal node and one
denominator factorial per tree edge, hence fewer than $3\cdot 2^{77}$ occurrences.
Their linear terms cancel exactly. The
entropy terms give the main terms in \cref{eq:factorial}.

Each floor in $J_\nu$ loses at most one on the logarithmic scale,
since $\lfloor z\rfloor\ge z/2$ for $z\ge1$. The leading order
$d_0$ of the seed is at most $7^5$, by iterating
$d\mapsto 2md+1\le7d$ five times from one. With
$D=2\cdot a\cdot n\cdot d_0$, we have
$\log_2(D+1)\le1700\ell$, and
$\log_2(U+1)\le1610\ell$.
Combining \cref{eq:dimensions,eq:moment,eq:weight,eq:factorial} with the bounds on
$D$ and $U$ gives
\begin{equation}\label{eq:errors}
\begin{aligned}
\left|a^{-1}\log_2 A-(1-3/r_o)U\right|&\le E,\\
a^{-1}\log_2 B&\ge (1-3/r_i)hU-E,\\
a^{-1}\log_2 G&\le hU+E,\\
\frac1{2a}\log_2\left(\frac{\sum_j s_j^\theta}{G}\right)
&\le \left(1+\frac1a+\frac{289\theta^2}{8\ln2}\right)U+E .
\end{aligned}
\end{equation}

For the estimate of $\sum_j s_j^\theta$ in \cref{eq:errors} the errors total at most
$(1700+2^{92})\ell/a+2^{167}\ell+2^{82}+1610\ell<E$.
For the dimensions $A,B,G$ the error is at most
$2(2^{92}\ell+2^{77})<E$.

Finally $E/U<10^{-20}$. Let $z:=10^{-20}$ and $v:=1-3/r_o$.
Substituting the rational bounds on $h,\ln2$ from \cref{sec:law} gives
\begin{equation}\label{eq:finite}
\begin{aligned}
\log_A B &\ge \frac{.997\cdot.4636-z}{v+z}>.4622,\\
\log_A G &\le \frac{.4638+z}{v-z}<.49,\\
\log_A\left(\frac{\sum_j s_j^\theta}{G}\right)
&\le \frac{2(1+1/a+289\theta^2/(8\cdot.69314)+z)}{v-z}
<2+9\cdot10^{-11}.
\end{aligned}
\end{equation}

Clearing denominators reduces \cref{eq:finite} to integer comparisons.
Thus $n=2^{1000}D_0\ell$ suffices for \cref{eq:prime-base} at every prime and for
\cref{eq:base} at $p=2$. The dimensions are polynomial in $p$ with fixed exponents.
One can check the comparisons without enumerating type words.

\end{document}